\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The integer lattice maximizes the covering radius},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={The Euclidean covering radius of stable lattices},
  pdfkeywords={Stable lattices, covering radius, geometry of numbers, Voronoi cells}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\vol}{\operatorname{vol}}

\newcommand{\E}{\mathbb E}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Vor}{\operatorname{Vor}}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\LL}{\mathcal L}
\begin{document}
\title{The integer lattice maximizes the covering radius}
\titlerunning{The integer lattice maximizes the covering radius}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{15 December 2026}
\maketitle
\begin{abstract}
We give a computer-assisted proof of the Shapira--Weiss conjecture.
Let \(L\) be a lattice of covolume one in \(\mathbb R^n\) such that
every nonzero sublattice has covolume at least one in its span.
Then its Euclidean covering radius satisfies \(\mu(L)\le\sqrt n/2\),
with equality precisely for orthogonal images of \(\mathbb Z^n\).

The proof relates the maximum and the mean of the squared distance
on the torus. We translate a uniform point by a variable fraction
of a deepest displacement and add a Gaussian whose variance depends on
that fraction. Averaging over a gamma distribution gives a Fourier
estimate that remains effective as the mean approaches its cubic
value. We combine it with an entropy bound for one-dimensional
projections and an induction on weighted sums of the maximum and the mean.
The same family of weights works in every dimension. A single argument
based on Gaussian transport and a quadratic tilt gives the required moment
bounds, including the sharp bound on the mean through dimension \(57\).
The auxiliary finite inequalities are checked by exact arithmetic.

\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT 6.3 Astra},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}\label{sec:theorem}
How far can a point in Euclidean space lie from the nearest lattice
point? For a full-rank lattice \(L\subset\R^n\) the largest possible
distance is the \emph{covering radius}
\[
            \mu(L)=\max_{x\in\R^n}\min_{v\in L}\|x-v\|.
\]
For \(n\ge2\) the lattices \(\operatorname{diag}(t,t^{-1},1,\ldots,1)\Z^n\)
have covolume one and covering radius at least \(t/2\).

We work in the Euclidean span of each lattice, also when taking duals,
quotients, Voronoi cells and covering radii. Write \(\det J\) for the
covolume of \(J\) in that span.
A lattice \(L\) is \emph{stable} if \(\det L=1\) and \(\det J\ge1\)
for every nonzero sublattice \(J\subseteq L\). The lattice \(\Z^n\)
is stable by Cauchy--Binet applied to an integer basis matrix of \(J\).
Its deepest points are the translates of \((1/2,\ldots,1/2)\) by
lattice vectors.

In 2013 Shapira and Weiss~\cite{SW13,SW} proposed the bound
\(\mu(L)\le\mu(\Z^n)\) for stable \(L\) as a sufficient condition for
Minkowski's conjecture on products of linear forms. Regev posed this
bound as Question~6.1 in~\cite{Regev}. Safra calls it the
\emph{Shapira--Weiss conjecture} in~\cite[Conjecture~4.14]{Safra}.
We obtain the bound in every dimension and determine all maximizers.

\begin{theorem}\label{thm:main}
Let \(L\) be a stable lattice of rank \(n\ge1\). Then
\[
                  \mu(L)\le \frac{\sqrt n}{2}.
\]
Equality holds if and only if \(L=O\Z^n\) for an orthogonal matrix \(O\).
\end{theorem}

\subsection{The covering problem and Minkowski's product conjecture}
Woods~\cite{Woods} proposed the same upper bound for unimodular
\emph{well-rounded} lattices, whose shortest nonzero vectors span
the ambient space. Regev, Shapira and Weiss~\cite{RSW} gave
counterexamples in every dimension \(n\ge30\), and Chen and
Xu~\cite{CX} extended this to \(n\ge24\). Stability imposes conditions
on volumes in all ranks. The distinction between these hypotheses
is essential.

For a unimodular lattice \(L\), the infimum form of Minkowski's
product conjecture asks for
\[
       \sup_{x\in\R^n}\inf_{v\in L}\prod_{i=1}^{n}|x_i-v_i|
           \ \le\ 2^{-n}.
\]
Shapira and Weiss~\cite[Equation~(1.5) and Corollary~5.1]{SW}
deduced this bound from the covering conjecture in the same dimension
using diagonal orbit closures. Solan~\cite{Solan} showed that the orbit
itself contains a stable lattice \(DL\), with \(D\) positive diagonal
and \(\det D=1\). Applying the covering bound at \(Dx\) gives a \(v\in L\)
with
\[
       \prod_{i=1}^{n}|x_i-v_i|
       \le \left(\frac{\|D(x-v)\|^2}{n}\right)^{n/2}\le 2^{-n}.
\]
This also gives the pointwise equality case formulated in
\cite[Theorem~1.1]{KOW}. Suppose no $v$ gives strict inequality.
Then $Dx$ is a deepest point of $DL$ and $DL=O\Z^n$ by
Theorem~\ref{thm:main}. Its nearest displacements form
$O\{\pm1/2\}^n$. Equality in the arithmetic-geometric mean
inequality forces every coordinate of every such displacement to
have modulus $1/2$. Thus $O$ permutes the vertices of the cube
and is a signed permutation matrix, as seen by taking differences
along edges. Hence $DL=\Z^n$ and $Dx\in(1/2,\ldots,1/2)+\Z^n$.
Conversely these conditions give minimum product $2^{-n}$.
The infimum over $v$ is upper semicontinuous in $x$ and so attains
its maximum on the compact torus. This also settles equality in
the supremum formulation.

Shapira and Weiss established the covering bound through dimension
\(7\)~\cite[Section~5]{SW}. Kathuria, Hans-Gill and Raka~\cite[Theorem~1]{KHR}
proved a related result under weaker hypotheses on a Korkin--Zolotarev
reduced basis in the same range.

\paragraph{The second moment.}
On \(\R^n/L\) with Haar probability measure, let
\[
 M(L)=\int_{\R^n/L}\dist(x,L)^2\,dx
     =\frac{1}{\det L}\int_{\Vor(L)}\|x\|^2\,dx ,
\]
where \(\Vor(L)\) is the Voronoi cell of the origin.
Autissier~\cite{Au} and independently Magazinov~\cite{Mag} proved
\(\mu^2\le3M\). Magazinov characterized equality by the existence of
an orthogonal basis. For a stable lattice such a basis must be
orthonormal. Thus \(12M\le n\) suffices for both conclusions of
Theorem~\ref{thm:main}. The cube attains \(4\mu^2=12M=n\).

The September 2026 draft of Ordentlich, Weiss and
Klartag~\cite[Theorem~1.2]{OWK} establishes \(12M\le n\) for stable
lattices through rank \(42\). This already implies both the covering
bound and its equality case in those ranks. We extend the sharp
moment bound through rank \(57\) in Section~\ref{tilt:sec}.
Our covering argument works in all ranks by estimating how
much is lost in passing from \(3M\) to \(\mu^2\).

\paragraph{The product problem in all dimensions.}
In a draft dated 12 December 2026, Klartag, Ordentlich and
Weiss~\cite[Theorem~1.1]{KOW} claim the product inequality and its
equality case in every dimension. The authors credit Astra~6.3 and
state that they have yet to verify the proof. Their Theorem~3.1 gives
\[
  12M-n\le \frac{n-R_2}{21}-\frac{(n-R_2)^2}{504n},
  \qquad R_2=\min_{T\in\mathcal A(L)}\tr(T^2),
\]
where \(\mathcal A(L)\) is defined in~\eqref{eq:traceintro}. This permits
a positive excess for \(R_2<n\). The key step
in~\cite[(6.1)--(6.2)]{KOW} uses a translate \(z+L\) on which
\(\prod_i|y_i|\ge2^{-n}\) for \emph{every} \(y\in z+L\). This
controls a sum of logarithms in their Fourier argument. The condition
\(\|y\|\ge\sqrt n/2\) on the same translate provides no such control.
For example, rotate \(\Z^2\) and its deepest point \((1/2,1/2)\)
through \(45^\circ\). The rotated point \((0,1/\sqrt2)\) still has
distance \(1/\sqrt2\) from the rotated lattice and has coordinate
product zero.

\subsection{Comparison of covering bounds}\label{sec:related}

Table~\ref{tab:bounds} gives the Euclidean consequences of several
estimates. Our proofs adapt the layer, first variation and transport
arguments of~\cite{OWK,KOW}. We include the derivations and do not
assume the proposed product theorem.

\begin{table}[!ht]
\centering
\small
\caption{Upper bounds on \(2\mu(L)/\sqrt n\) for stable lattices. Decimals are rounded up.}
\label{tab:bounds}
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\hline
Source & Range & Bound & Decimal\\
\hline
Ordentlich, Weiss and Klartag~\cite{OWK} & \(n\le42\) & \(1\) & \(1\)\\
Letwin, Reis and Rothvoss~\cite{LRR} & All \(n\) & \(2\sqrt{2e/\pi}\) & \(2.6310\)\\
Klartag, Ordentlich and Weiss~\cite{KOW} & All \(n\) &
\(\sqrt{6/\pi}\,e^{-97/320}\) & \(1.020600\)\\
\hline
Theorem~\ref{thm:main} & All \(n\) & \(1\) & \(1\)\\
\hline
\end{tabular*}
\end{table}

\noindent
The first and third rows use \(\mu^2\le3M\).
In the third row, Appendix~A of~\cite{KOW} gives
\(M\le n e^{-97/160}/(2\pi)\), slightly improving the rounded
estimate \(12M\le25n/24\) in their introduction.
For the second row, specialize~\cite[Theorem~1.2]{LRR} to the
Euclidean unit ball and use
\(\mu(L)\le\sqrt{2e/\pi}\,\E\|G\|\le\sqrt{2en/\pi}\)
for a standard Gaussian \(G\) in \(\R^n\).

\paragraph{Other covering problems.}
Letwin, Reis and Rothvoss~\cite[Theorem~1.3]{LRRip} credit Astra~6.3
with the proof that \(L+4\sqrt{P_K}\,K=\R^n\) for isotropic convex
bodies \(K\) with Poincar\'e constant \(P_K\). They normalize the
covariance to the identity, so the isotropic ball has radius
\(\sqrt{n+2}\). The resulting bound is
\(\mu(L)\le4\sqrt{P_K(n+2)}\), where \(P_K\ge1\) by testing a linear
function. The gain in that theorem is uniformity over isotropic
bodies. In a different direction, OpenAI~\cite[Theorem~1.1]{OAIC}
constructs a lattice of covering density \(O(n\log n)\) for each
convex body. Here we fix the ball and seek an upper bound valid
for \emph{every} stable lattice.

\paragraph{Gaussian mass and closest vectors.}
Regev~\cite[Question~2.2]{Regev} asks whether \(\Z^n\) maximizes
\(\sum_{v\in L}e^{-t\|v\|^2}\) for every \(t>0\). Kominers~\cite{Kom,KomA}
proves this for integral unimodular lattices through rank \(32\) and for
Construction~A lattices from binary self-dual codes in all ranks.
Covering instead concerns the smallest mass among translates, since
\[
 \dist(x,L)^2
    =\lim_{t\to\infty}-\frac1t\log\sum_{v\in L}e^{-t\|x-v\|^2}.
\]
Indeed, factoring out a nearest term leaves a sum bounded below by
one and above by its value at \(t=1\) for all \(t\ge1\).

The four papers of Anthropic~\cite{Anthropic} use related Gaussian
estimates in lattice algorithms. Paper~1, Corollary~13.2(b), gives
an absolute distance bound for rational targets in module lattices.
For a stable input of Euclidean rank \(n\), their parameter
\(\eta_{\det}\) equals one. Taking \(\lambda=1\) gives the bound
\((\sqrt n+7)^2/(2\pi(1+1/(30n)))\).
The shifted Gaussian estimates in Papers~2--4
(Lemma~5.3, Lemma~1.6 and Fact~2.1, respectively) require sufficiently
wide Gaussians. The limit above requires arbitrarily narrow ones.
Their Lean formalization derives the reverse Minkowski theorem of
Regev and Stephens-Davidowitz~\cite{RSD} using the proof
of Letwin, Reis and Rothvoss~\cite{LRR}.

\subsection{Two estimates for the same dual invariant}
Let \(L^*=\{v\in\operatorname{span} L:\langle v,L\rangle\subseteq\Z\}\). For a real symmetric
matrix \(T\) write \(T[v]=v^{\mathsf T}Tv\) and define
\begin{equation}\label{eq:traceintro}
 \mathcal A(L)=\{T=T^{\mathsf T}\succeq0:T[v]\ge1\ (0\ne v\in L^*)\},
 \qquad R(L)=\min_{T\in\mathcal A(L)}\tr T .
\end{equation}
This is the restriction of the determinantal program of Dadush and
Regev~\cite[Theorem~4.6]{DR} to constraints on lines. Indeed, for a
primitive \(v\in L^*\), the determinant of the compression of \(T\)
to \(\R v\) is \(T[v]/\|v\|^2\), and \(\det(L^*\cap\R v)=\|v\|\).
For stable \(L\) the identity is feasible by duality. In the full
program the constraint \(\det T\ge1\) would force the optimal trace
to equal \(n\). Keeping only lines allows \(R\) to vary.
For the cube the coordinate constraints still force \(R=n\).

We use \(R\) twice. First, it bounds the cost of adding a Gaussian
to a fractional translation of a deepest point of the torus.
Second, the difference \(n-R\) controls the possible excess in the
second moment. Write
\[
       \tau=n-R,\qquad E=12M-n,\qquad \Delta=4\mu^2-n .
\]
We will prove the stronger assertion
\begin{equation}\label{eq:mixed}
                    \Delta+0.0001E\le0
\end{equation}
for every stable lattice, with equality only at orthogonal images of
\(\Z^n\). Since \(\Delta\le E\), this implies Theorem~\ref{thm:main}.
The main difficulty is to rule out a simultaneous increase in the
maximum and the mean. The following two estimates link both to \(\tau\).

All terminating decimals in inequalities denote exact rational numbers.

\begin{proposition}[Fourier bounds]\label{prop:fourier}
If $E,\tau\ge0$, then for $i=1,2,3$ we have
\begin{equation}\label{eq:combined}
 \Delta\le a_i n+b_i E-c_i\tau,\qquad b_i=1+a_i-c_i,
 \qquad
 \begin{array}{c|rrr}
 i&1&2&3\\ \hline
 10^8 a_i &47&335&2345\\
 10^4 c_i &154&291&372
 \end{array}
\end{equation}
\end{proposition}

\begin{proposition}[Moment bound]\label{prop:mom}
Put $\lambda=0.03$. If $L$ is stable and $E>0$, then
\begin{equation}\label{eq:mainmom}
                    \tau>19.5+E/\lambda .
\end{equation}
\end{proposition}

Thus $E\le\lambda\tau$ for every stable lattice. The additive
term in~\eqref{eq:mainmom} will also give a lower bound on the rank
of any counterexample. Section~\ref{mt:sec} gives a stronger estimate
at the end of the proof.

\subsection{The sharp comparison with the second moment}
We need only the inequality. The equality case of
Theorem~\ref{thm:main} will follow from the same induction as the bound.

\begin{lemma}[Autissier and Magazinov]
\label{lem:rigid}
Every lattice satisfies \(\mu^2\le3M\).
\end{lemma}
\begin{proof}
Write \(V=\Vor(L)\) for the closed Voronoi cell at zero. Choose a shortest
representative \(Z(a)\in V\) of each torus class \(a\), breaking ties
measurably. Ties lie on a null set. If \(U\) is Haar uniform, \(Z(U)\) is
uniform in \(V\) and has mean zero by symmetry. Fix a deepest class \(z\).
For independent Haar points \(U_1,U_2\) take \(U_3=z-U_1-U_2\), as in
the three-summand construction of~\cite{KOW}. These three points are
pairwise independent. The sum of their lifts represents \(z\), giving
\[
             \mu^2\le\E\big\|Z(U_1)+Z(U_2)+Z(U_3)\big\|^2=3M .\qquad\qed
\]
\end{proof}

\subsection{How the induction avoids a dimension bound}
Since $\Delta\le E$, a counterexample to~\eqref{eq:mixed} must have $E>0$.
Combining the last row of~\eqref{eq:combined} with~\eqref{eq:mainmom}
already rules out large $E/n$. The opposite regime is harder.
Even when $E$ stays bounded, the terms $a_i n$ grow with $n$.
Every fixed positive Gaussian variance loses something on the cube.

We let the variance depend on the translation and on a parameter
$\varepsilon$ tending to zero. A trigonometric polynomial and a
gamma average keep the loss on the cube of order $\varepsilon^3$,
while the coefficient of $\tau$ is of order $\varepsilon$. For
$E\ge0$ and $\Delta+vE\ge0$ with $0\le v\le1/30$ this gives
\[
 \frac{\tau}{n}\le\frac{\varepsilon^2}{34}+
             \frac{7}{2\varepsilon}\frac En\qquad(0<\varepsilon\le0.007).
\]
Choosing $\varepsilon$ proportional to $(E/n)^{1/3}$ yields
$\tau/n=O((E/n)^{2/3})$ near zero.

Cut the lattice along a proper section of minimum covolume and
normalize the two factors. The linear terms in the change of scale
cancel, leaving a cost of order $(\tau/n)^2$. To pay for it we prove
a family of inequalities
\[
                    \Delta+vE\le(n-1)Q .
\]
The two factors use only $(n-2)Q$ between them. The saving $Q$
should be of order $(E/n)^{4/3}$ near zero. We therefore start
with $v-0.0001$ proportional to $t$ and $Q$ of order $t^4$.
Maximizing $vE-(n-1)Q$ selects the right scale $t$ automatically.
For larger $t$ we use the three fixed Fourier bounds and the entropy
of projections onto dual directions to move from one weight to the next.
The same weights work in every dimension.

\paragraph{Organization.}
Sections~\ref{sec:geo} and~\ref{px:saddle} develop the section
inequalities and the first variation of the trace minimum.
Section~\ref{sec:fourier} proves Proposition~\ref{prop:fourier}
and the estimate for small $E/n$.
Section~\ref{sec:contacts} then proves Theorem~\ref{thm:main}
assuming Proposition~\ref{prop:mom}. The remaining sections establish
the moment bound. Gaussian transport in Section~\ref{tr:sec} gives
an entropy inequality for quadratic tilts of symmetric convex bodies.
Section~\ref{tilt:sec} applies it to Voronoi cells, giving
\(12M\le n\) through rank \(57\) and
\(12M\le1.02387n-0.16\sqrt n\) in higher ranks.
Section~\ref{mt:sec} uses these estimates to close the induction on
the trace deficit. Appendix~\ref{app:cert} gives the verification procedure.

\section{The geometry of lattice sections}\label{sec:geo}

\subsection{Orthogonal quotients}
A \emph{section} \(J=L\cap H\) is taken in a subspace \(H\) spanned by
lattice vectors. Equivalently, \(J\) is a primitive sublattice, meaning
that \(L/J\) has no torsion. We realize this quotient as the orthogonal
projection \(Q=\operatorname{proj}_{H^\perp}L\). Extending a basis of \(J\)
to one of \(L\) gives a block triangular basis and, by dualizing,
\[
 \det L=\det J\det Q,\qquad
 L^*\cap H^\perp=Q^*,\qquad \operatorname{proj}_H L^*=J^* .
\]
Thus sections of a unimodular lattice and its dual in orthogonally
complementary subspaces have equal determinants. This proves stability of the dual, since
passing from a sublattice to its saturation can only decrease the
determinant. If \(L\) is stable and \(\det J=1\), both \(J\) and \(Q\)
are stable. Indeed a sublattice of \(Q\) lifts, together with \(J\), to
a sublattice of \(L\) of the same determinant.

\begin{lemma}\label{lem:round}
For a section and quotient as above,
\[
 M(L)\le M(J)+M(Q),\quad R(L)\le R(J)+R(Q),\quad\mu(L)^2\le\mu(J)^2+\mu(Q)^2.
\]
Equality in the first inequality requires \(L=J\perp Q\).
If \(Y_1,Y_2\) are feasible for \(J,Q\) respectively, then
\(Y_1\oplus Y_2\) is feasible for \(L\).
\end{lemma}
\begin{proof}
Round a target first to the nearest layer in the quotient and then to
the nearest point within that layer. For a Haar target its quotient is
Haar, and conditionally the remaining class modulo \(J\) is Haar on
\(H/J\), by translation invariance. The two errors are orthogonal,
which proves the moment inequality. Bounding both errors by their respective covering radii proves the radius inequality for every target. For feasibility, a nonzero dual
vector either has nonzero projection to \(J^*\) or lies in \(Q^*\).
Taking traces proves the second bound.

A lift of \(v\in Q\) defines a shift in \(H/J\), additively in \(v\).
If some shift is nonzero, choose a shortest \(v\in Q\) with this
property. Then \(v/2\in\Vor(Q)\). Indeed, any \(w\in Q\) closer to
\(v/2\) than zero would satisfy
\(\|w\|^2+\|v-w\|^2<\|v\|^2\), forcing both shifts to vanish.
Let \(a\in H\) represent the shift of \(v\), and
take a target with components \(a\) and \((1/2-\epsilon)v\). The first
rounding selects the zero layer, costing
\(\dist(a,J)^2+(1/2-\epsilon)^2\|v\|^2\) in total. The layer \(v\)
costs at most \((1/2+\epsilon)^2\|v\|^2\), strictly less for sufficiently
small \(\epsilon>0\). The strict saving persists on an open set. Hence
equality forces all shifts to vanish.\qed
\end{proof}

\begin{lemma}[Compactness and variation]\label{lem:compact}
The stable lattices in a fixed rank form a compact set. If all proper
nonzero sections have determinant greater than one, small unimodular
deformations preserve stability. The function \(M\) is continuous and,
for any symmetric matrix \(D\),
\[
 \left.\frac{d}{dt}\,12M(e^{tD/2}L)\right|_{t=0}
     =\tr(DC),\qquad C=12\E Z(U)Z(U)^{\mathsf T}.
\]
Every feasible \(T\) is positive definite. In a neighborhood of such
a form only finitely many dual constraints need to be imposed.
\end{lemma}
\begin{proof}
Stability is closed in basis coordinates, and the shortest vector
has length at least one, so Mahler's compactness criterion applies.
Volumes of rank-\(j\) sublattices are norms of nonzero elements of
\(\bigwedge^j L\). This is a lattice, and each small deformation
changes these norms by factors uniformly close to one. Thus only
finitely many constraints can approach equality locally. For the
variation, pull the integral back to a fixed bounded fundamental
region. Locally only finitely many lattice sites can be closest.
Almost everywhere the minimizing site is unique, so we can differentiate
the squared distance for that site. The difference quotients are
uniformly bounded, which gives the formula and continuity.

If \(T\) were singular, the volume of
\(\{x:(T+\epsilon I)[x]<1\}\) would tend to infinity as
\(\epsilon\downarrow0\), contradicting Minkowski's convex body theorem
on \(L^*\). Positive definiteness gives a uniform lower eigenvalue
bound near \(T\), proving local finiteness.\qed
\end{proof}

\subsection{Filtering a section}
Fix a primitive \(w\in L^*\), put \(s=\|w\|^2\), \(u=w/\sqrt s\),
and let \(\Gamma=L\cap u^\perp\). If \(L\) is unimodular then
\(\det\Gamma=\sqrt s\). When \(L\) is stable, decompose \(\Gamma\)
into successive orthogonal quotients as follows~\cite{RSD,OWK}.
Choose a nonzero sublattice minimizing \((\det J)^{1/\rk J}\), then
continue in the orthogonal quotient until the rank is zero.
The minimum exists by exterior discreteness. The minimizer is primitive
and becomes stable upon rescaling to determinant one. Lifting a factor
of smaller scale would contradict minimality of the preceding factor.
The factors therefore have the form \(\sqrt{t_i}J_i\), with \(J_i\)
stable of rank \(h_i\), and
\begin{equation}\label{eq:filt}
 \begin{gathered}
  1\le t_1\le\cdots\le t_m,\qquad \prod_i t_i^{h_i}=s,\\
  U:=\sum_i h_i(t_i-1)\le s-1,\qquad M(\Gamma)\le\sum_i t_i M(J_i).
 \end{gathered}
\end{equation}
The lower bound on the scales uses stability of \(L\), the bound on \(U\) follows
by expanding the product, and the last bound follows from
Lemma~\ref{lem:round}. A \emph{prefix} is the primitive section in
the sum of the first few factor spaces. In particular its determinant
is the product of those factor determinants. We also allow the empty
prefix, with determinant one and moment zero.

For a lattice \(\Lambda\) of rank \(j\) write \(\lambda_1(\Lambda)\)
for its minimum nonzero length. We use Blichfeldt's bound
\[
 \lambda_1(\Lambda)^2\le G_j(\det\Lambda)^{2/j},\qquad
 G_1=1,\quad G_j=\frac2\pi\Gamma_{\rm E}(2+j/2)^{2/j}\quad(j\ge2),
\]
where \(\Gamma_{\rm E}\) is Euler's gamma function. To see it, normalize
the minimum to one. For the \(m'>0\) representatives \(x_i\) of a class
in the open ball of radius \(1/\sqrt2\),
\[
 m'(m'-1)/2\le\sum_{i<j}\|x_i-x_j\|^2
       =m'\sum_i\|x_i\|^2-\big\|\textstyle\sum_i x_i\big\|^2.
\]
Thus the periodization of \((1-2\|x\|^2)_+\) is at most one. Integrating
on a fundamental region gives
\(\det\Lambda\ge(\pi/2)^{j/2}/\Gamma_{\rm E}(2+j/2)\).
Rank one is immediate.

Write the last factor as \(\sqrt t\,J\) of rank \(j\). The dual section
annihilating the preceding prefix has rank \(j+1\), determinant
\(\sqrt{s/t^j}\), and contains \(w\). Its projection along \(w\)
is \(t^{-1/2}J^*\), since projection of \(L^*\) onto \(u^\perp\)
gives \(\Gamma^*\) and orthogonality to the prefix is preserved.
A lift can be adjusted by multiples of \(w\) to have component along
\(u\) of magnitude at most \(\sqrt{s}/2\). Thus with
\(m_0=\lambda_1(L^*)^2\),
\begin{equation}\label{eq:last}
 m_0^{j+1}t^j\le G_{j+1}^{j+1}s,\qquad
 m_0\le \lambda_1(J^*)^2/t+s/4.
\end{equation}
The first bound applies Blichfeldt to that dual section. We use the
second especially for \(j=1\), when \(\lambda_1(J^*)=1\).

\subsection{The gain from changing layers}
\begin{lemma}[Layer inequality, cf.~{\cite{OWK,KOW}}]\label{lem:layer}
For any lattice and any primitive \(w\in L^*\), keep the notation
\(s,u,\Gamma,C\) above. Then
\[
 C[u]\ge 1/s,\qquad 12M(L)+C[u]\le12M(\Gamma)+2/s .
\]
\end{lemma}
\begin{proof}
The scalar \(\langle w,Z(U)\rangle\) is uniform modulo one. Its second
moment is therefore at least \(1/12\), proving the first claim, as in~\cite[Lemma~1.1]{Mil}.

Write \(L=\Gamma+\Z(v+u/\sqrt s)\) with \(v\perp u\). A Haar target
is represented by \(a+tu/\sqrt s\) with \(a\) uniform modulo \(\Gamma\)
and \(t\) independent uniform on \([0,1]\). In units of \(1/s\) its
squared distance is the minimum over integers \(j\) of
\[
                 (t-j)^2+h_j,\qquad h_j=s\dist(a-jv,\Gamma)^2.
\]
Write $f(t)$ for this minimum. Let $T_j$ be the time when the minima
over $i\le j$ and $i\ge j+1$ coincide. It exists and is unique.
Indeed, after subtracting $t^2$, the two minima are continuous and
locally finite lower envelopes of lines. All slopes in the first
family exceed all slopes in the second by at least two, so the
difference increases at least twice as fast as $t$. By nesting,
$T_{j-1}\le T_j$, and $j$ wins throughout the open interval between
them. Set
\[
 g_j=f(T_j)-(T_j-j)^2=f(T_{j-1})-(T_{j-1}-j)^2\le h_j .
\]
For distinct endpoints both expressions equal $h_j$ by continuity.
For coincident endpoints they agree automatically. Subtracting the
expressions for $g_j$ and $g_{j+1}$ at their common endpoint gives
\[
 T_j=j+\tfrac12+d_j,\qquad d_j=(g_{j+1}-g_j)/2 .
\]
All offsets $T_j-j$ are uniformly bounded since $0\le h_i\le
s\mu(\Gamma)^2$ and a nearest integer is always available. The crossings
are measurable by comparison of the two minima at rational times.
The sequence $(h_j,g_j,d_j)_{j\in\Z}$ is stationary since shifting indices
translates $a$ modulo $\Gamma$ and shifts the time variable accordingly.
When integrating the contribution of index \(j\) over \(0\le t\le1\),
substitute \(t-j\). In expectation this is the contribution for index zero
on \([-j,1-j]\). These intervals partition the line up to endpoints.
Consequently the scaled vertical contribution is
\[
 V_0=\E\int_{-1/2+d_{-1}}^{1/2+d_0}t^2\,dt
     =1/12+\E d_0^2 .
\]
The scaled horizontal contribution is
\[
 H_0=\E\big[g_0(1+d_0-d_{-1})\big]
     =\E g_0+\E[(g_0-g_1)d_0]=\E g_0-2\E d_0^2.
\]
Here \(g_0\) can replace \(h_0\) on every positive-length interval.
Since \(sM(L)=H_0+V_0\), \(sC[u]=12V_0\), and
\(\E g_0\le\E h_0=sM(\Gamma)\), the bound follows.\qed
\end{proof}

\section{The first variation of the trace minimum}\label{px:saddle}

For a lattice $L$ in its span and parameters $b>1$, $p\ge0$, set
\[
 S=S(L)=\min_{T\in\mathcal A(L)}
       \bigl(\tr T+p\tr(T-bI)_+\bigr).
\]
Here the positive part replaces negative eigenvalues by zero. The choice
$p=0$ gives $S=R$. For stable $L$ we have $R\le S\le n$ by feasibility of
$I$. The penalty on eigenvalues above $b$ will control the cost of
rescaling sections. The argument follows the active constraints and
projection method of \cite[Section~3]{KOW}. For the linear trace
objective the optimizer need not be unique, and the spectral penalty
can have a corner. We choose a subgradient and a minimizing form
together to obtain the stationarity condition below.

\begin{lemma}\label{px:variation}
The minimum is attained and is continuous in the lattice. There are an
optimizer $T$, a matrix $0\preceq Q\preceq pI$ commuting with $T$, and
a finite set of primitive dual vectors $v$ with positive weights $a_v$,
one sign per line, such that
\begin{align}
 TQ&=bQ+p(T-bI)_+,\qquad P=I+Q=\sum_v a_v vv^{\mathsf T},\label{px:frame}\\
 T[v]&=1,\qquad \sum_v a_v=\tr(TP)=S+b\tr Q.\label{px:mass}
\end{align}
Suppose also that $L$ is a local maximizer at fixed covolume of
$E-f(n-S)$, where $E=12M(L)-n$ and $f$ is continuously differentiable
and nondecreasing. With $k=f'(n-S)$ and $C=12\E ZZ^{\mathsf T}$ for the
shortest lift $Z$ of a Haar point, the choices can be made so that
\begin{equation}\label{px:stat}
 C+kTP=\xi I,\qquad
 \xi=1+\frac{E+k(S+b\tr Q)}n .
\end{equation}
For a subspace $W$ such that $L\cap W^\perp$ spans $W^\perp$, let $Q_0$
be the compression of $Q$ to $W^\perp$, and $\tr_W Q$ the trace of the compression to $W$.
Any feasible form $Y$ for $L\cap W^\perp$ satisfies
\begin{equation}\label{px:project}
 \tr Y+\tr Q_0(Y-bI)\ \ge\ S+b\tr_W Q-\sum_{v\in W}a_v .
\end{equation}
\end{lemma}

\begin{proof}
A sufficiently large scalar multiple of $I$ is feasible. Feasible trace
sublevels are compact. By Lemma~\ref{lem:compact} every feasible form
is positive definite and only finitely many constraints matter locally
at an optimum. Under a small linear change $L\mapsto AL$ the
feasible forms become $ATA^{\mathsf T}$ for $T$ in the original feasible
set. The minimizing $T$ remain uniformly bounded by comparison with one
fixed feasible form and the lower bound on the least singular value of
$A$.

The objective equals the maximum over $0\preceq Q\preceq pI$ of
\[
 F(T,Q)=\tr T+\tr Q(T-bI).
\]
This also proves local Lipschitz continuity of $S$, by comparing the
objectives at the two optimizers on the common bounded domain. There is
a $Q$ with $F(T,Q)\ge S$ for every feasible $T$. To see this, first
impose the inequalities for a finite list $T_1,\ldots,T_m$. If their
intersection were empty, the compact convex image
$\{(F(T_i,Q))_{i=1}^m:0\preceq Q\preceq pI\}$ would be strictly
separated from $[S,\infty)^m$. The separating functional can be taken
with nonnegative coefficients summing to one. The corresponding convex
combination of the $T_i$ would then have objective below $S$.
Compactness gives the simultaneous assertion.

Every such $Q$ pairs with every primal optimum $T$ to give a saddle
point. Maximizing in an eigenbasis of $T$ forces $Q=pI$ on eigenvalues
above $b$ and $Q=0$ below $b$, giving the first identity
in~\eqref{px:frame}. Minimization of $\tr(PT)$ puts $P$ in the cone
generated by $vv^{\mathsf T}$ for the active constraints $T[v]=1$.
Otherwise separation yields a symmetric $H$ with $\tr(PH)<0$ and
$H[v]\ge0$ on every active vector, so $T+\epsilon H$ is feasible and
improves the linear objective for small $\epsilon>0$. The active vectors
are primitive by feasibility. Combining signs and taking the trace
against $T$ proves~\eqref{px:mass}.

For traceless symmetric $D$ write $A_t=\exp(tD/2)$ and $S_t=S(A_tL)$.
Choose $T_t$ in the original domain so $A_tT_tA_t$ is optimal at $t$.
For any original dual optimum $Q$,
\[
 S_t-S\ge F(A_tT_tA_t,Q)-F(T_t,Q).
\]
As $t\downarrow0$, any subsequential limit $T$ of $T_t$ is an original
optimum. Dividing by $t$ and passing to such a limit on the right gives
$\tr(DTP)$ since $T$ and $P$ commute. Hence the lower right derivative
of $S_t$ is at least the minimum of this trace over the original saddle
pairs. The derivative of $12M$ is $\tr(DC)$. Since $S_t-S=O(t)$ and
$k\ge0$, local maximality implies
\[
 \min_{(T,Q)\ \mathrm{saddle}}\tr\bigl(D(C+kTP)\bigr)\le0 .
\]
The matrices $C+kTP$ form a compact convex set. Indeed saddle pairs form
a product of compact convex sets, and for a fixed dual optimum $Q_*$
we have $TP=T+bQ+(T-bI)Q_*$ on this product. Separation in the space of
traceless matrices therefore gives a scalar matrix in the set. Taking
traces yields~\eqref{px:stat}.

Finally, projection of $L^*$ onto $W^\perp$ gives $(L\cap W^\perp)^*$
by extending a basis of the primitive section. Test $Y$ against
the compression of~\eqref{px:frame}. Each nonzero projected vector
contributes at least its weight, so
$\tr((I+Q_0)Y)\ge S+b\tr Q-\sum_{v\in W}a_v$. Subtracting $b\tr Q_0$
gives~\eqref{px:project}.\qed
\end{proof}

\section{A Fourier bound for the covering radius}\label{sec:fourier}
We prove all three bounds of Proposition~\ref{prop:fourier} by the
same argument. We first work with an arbitrary lattice. The only
property of the trace minimizer
that we need is the frame in Lemma~\ref{px:variation} at $p=0$.

\subsection{Translation along the dual directions}

For a minimizer $T$ of $R$ we obtain finitely many primitive dual vectors $w$, one sign per pair, with $T[w]=1$ and weights $p_w>0$ such that
\[
             \sum_w p_w ww^{\mathsf T}=I,\qquad \sum_w p_w=R.
\]
Write $v$ for a primitive dual frequency up to sign, agreeing with the sign of $w$ when they are parallel. With $e_v=v/\|v\|$, the coefficients $\alpha_{wv}=p_w\langle w,e_v\rangle^2$ sum to one over $w$. Set $\alpha_{vv}=0$ if $v$ is absent from the frame.

Let $Z$ be the shortest lift and $f=\|Z\|^2$. We use Haar probability
on the torus, with characters $e^{2\pi i\langle w,x\rangle}$ for
$w\in L^*$. For a unit vector $e$ and $t>0$ put
$D_t f(x)=(f(x+te)-f(x))/t$. Comparing with the lift $Z(x)+te$ gives
\[
           0\le2\langle Z(x),e\rangle+t-D_t f(x).
\]
The right side integrates to $t$ by symmetry and translation
invariance. Thus $D_t f\to2\langle Z,e\rangle$ in $L^1$, with error
at most $2t$. Taking Fourier coefficients gives
$\widehat Z(w)=\pi i w\widehat f(w)$. Since $f$ is even, Parseval yields
\[
 \widehat Z(hv)=i u_h(v)e_v,\qquad u_h(v)\in\R,\qquad
 2\sum_v\sum_{h\ge1}u_h(v)^2=M.
\]
More generally, $|D_t f|\le2\mu+t$ by comparing in both directions.
For $g\in C^1([0,\mu^2])$ the mean value theorem and uniform continuity
of $g'$ give $D_t(g\circ f)-g'(f)D_t f\to0$ uniformly.
Taking coefficients as before, then applying Parseval in each coordinate,
we get, for $Y=f(U)$ at a uniform point $U$,
\begin{equation}\label{sm:cost}
 \lambda_1(L^*)^2\Var g(Y)
 \le\sum_w\|w\|^2|\widehat{g\circ f}(w)|^2
 =\pi^{-2}\E[Yg'(Y)^2].
\end{equation}
We will use this estimate in Section~\ref{tilt:sec}. On each frequency
line abbreviate $u_h=u_h(v)$ and $d=T[v]\ge1$. All translated products
below are justified by summability of the squared coefficients.

\begin{lemma}\label{tr:inc}
Set $\beta_{wv}=1$ for $w=v$ and $\beta_{wv}=d-3/4$ otherwise. For $r>0$ let
\[
 I_r=\sum_{h\ge1}(e^{-r\beta_{wv}h^2}-1)u_h^2,\qquad
 c(r)=6\sqrt r/\pi^{3/2}-3r/\pi^2.
\]
Then $2\sum_{v,w}\alpha_{wv} I_r\le -R\,c(r)/12$.
\end{lemma}
\begin{proof}
For distinct lines, let $k$ be a nearest integer to $a=\langle v,Tw\rangle$.
Then $1\le T[v-kw]=d-a^2+(a-k)^2\le d-a^2+1/4$.
For the parallel pair the squared pairing equals one. For $s$ a centered real Gaussian of variance $r/(2\pi^2)$ independent of uniform $U$, the variable
$\langle w,Z(U+sTw)-Z(U)\rangle$ is centered given $s$ and belongs to $s+\Z$. Its conditional second moment is at least $|s|-s^2$, by averaging the quadratic with roots $s$ and $s-\operatorname{sgn}(s)$ for $0<|s|\le1$. The bound is trivial otherwise. The average lower bound is $\E |s|-\E s^2=\sqrt r/\pi^{3/2}-r/(2\pi^2)=c(r)/6$. Multiplying by $p_w$, summing over $w$ and using Parseval gives
\[
 Rc(r)/6\le4\sum_{v,w}\alpha_{wv}\sum_{h\ge1}
       (1-e^{-rh^2\langle v,Tw\rangle^2})u_h^2
       \le -4\sum_{v,w}\alpha_{wv} I_r .\qquad\qed
\]
\end{proof}

\begin{lemma}\label{tr:cap}
For positive integers $m,h$ with $m\mid h$,
\begin{align*}
 2\sum_v\alpha_{vv}u_h^2&\le\frac{R}{2\pi^2 h^2},\\
 2\sum_v\alpha_{vv}(u_m^2-u_h^2)&\le
            \frac{R}{2\pi^2}\left(\frac1{m^2}-\frac1{h^2}\right).
\end{align*}
\end{lemma}
\begin{proof}
For $t>0$ define the probability density on the torus
\[
 D_t(x)=1-\frac{\langle Z(x+t e_v)-Z(x),e_v\rangle}{t}.
\]
Its integral is one by translation invariance. It is nonnegative
because $\|Z(x+t e_v)\|^2\le\|Z(x)+t e_v\|^2$ and
$\|Z(x)\|^2\le\|Z(x+t e_v)-t e_v\|^2$. For $h\ge1$ put
$C_h(t)=\widehat D_t(hv)$. For independent samples $A,B$ of density
$D_t$ we have $|C_h(t)|\le1$ and
\[
 1-|C_h(t)|^2=2\E\sin^2\!\big(\pi h\langle v,A-B\rangle\big)
           \le (h/m)^2(1-|C_m(t)|^2),
\]
using $|\sin(kx)|\le k|\sin x|$ for positive integers $k$.
By translation, $C_h(t)=-iu_h(e^{2\pi iht\|v\|}-1)/t\to
C_h=2\pi h\|v\|u_h$ as $t\downarrow0$.
Multiply the resulting bounds on $C_h^2/h^2$ and $C_m^2/m^2-C_h^2/h^2$ by $p_v/(2\pi^2)$ and sum over frame vectors.\qed
\end{proof}

\subsection{Fractional translations of a deepest hole}
Translating by a whole deepest displacement would test only one
cosine at each frequency. A shorter or longer translation tests
another phase. We restore the missing displacement before using the
covering radius. Its cost is quadratic because the difference of the
two random lifts has mean zero.

Let $y$ be a shortest lift of a deepest class $z$, so $\|y\|=\mu$. Fix an integer $q\ge2$ and set $\theta_v=4\pi\langle v,y\rangle/q$. For $1\le k<q$ and $r>0$ define
\[
 s_k=\frac{4k(q-k)}{q^2},\qquad
 H_{k,r}(v)=\sum_{h\ge1}u_h^2\left(1+2e^{-rdh^2}\cos(kh\theta_v)\right).
\]

\begin{lemma}\label{lem:trans}
For every $k,r$ as above,
\[
 2\sum_v H_{k,r}(v)\le3M-s_k\mu^2+\frac{rR}{2\pi^2}.
\]
\end{lemma}
\begin{proof}
Put $a=2k/q$. Let $U$ be uniform on $\R^n/L$ and $G$ an independent centered Gaussian of covariance $rT/(2\pi^2)$. Put $t=ay+G$. The vector
\[
 Z(U+t)-Z(U)+(1-a)y-G
\]
represents $z$, so its squared length is at least $\mu^2$. The difference of lifts has mean zero conditionally on $G$. On averaging and using $1-(1-a)^2=s_k$ we obtain
\[
 s_k\mu^2\le2M-2\E\langle Z(U+t),Z(U)\rangle+\frac{rR}{2\pi^2}.
\]
Parseval and the characteristic function of $G$ give
\[
 \E\langle Z(U+t),Z(U)\rangle
 =2\sum_v\sum_{h\ge1}u_h^2e^{-rdh^2}\cos(kh\theta_v).
\]
Substitution proves the assertion.\qed
\end{proof}

\subsection{Combining the three inequalities}

Fix a row $i$ and take $r_j=j/d_0$ with the following parameters.
The cutoff $h_0$ is used in the coefficient check below. The last two
columns give the numbers of intervals at the end of the subdivision.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.89\linewidth}{@{\extracolsep{\fill}}crrrrr@{}}
\hline
$i$ & $q$ & $d_0$ & $h_0$ & Parallel & Nonparallel\\
\hline
1 & 509 & 520000 & 1248 & $319\,515$ & $35\,193$\\
2 & 509 & 520000 & 1248 & $319\,515$ & $41\,874$\\
3 & 147 & 44000 & 363 & $26\,936$ & $14\,408$\\
\hline
\end{tabular*}
\end{center}
For each row, \texttt{anc/weights.py} supplies two integers $P,K$ and
three lists \texttt{H}, \texttt{I}, \texttt{C} of triples $(k,j,b)$ with positive
integer weight $b$. The first index in \texttt{I} is unused. In \texttt{C} set $u_0=0$ and use the convention $a_0=0$, $a_j=1/j^2$ for $j>0$. The triples satisfy $k\mid j$ in \texttt{C}, with
$j=0$ denoting a single coefficient cap. Put $S_H=\sum_H b$ and $D=\sum_H b s_k$.
In each triple of \texttt{H} we use the average
\[
  \overline H_{k,r}=(1-k/q)H_{k,r}+(k/q)H_{q-k,r}.
\]
It satisfies the same upper bound as $H_{k,r}$ since $s_{q-k}=s_k$.
The reason for averaging is that it reduces the phase check to a
finite set of angles.

We verify
\begin{align}
 F_{wv}&=\sum_H b \overline H_{k,r_j}(v)+\sum_I b I_{r_j}
        +\mathbf1_{\{w=v\}}\sum_C b(u_k^2-u_j^2)\notag\\
 &\ge (3S_H-3D+P)\sum_{h\ge1}u_h^2.\label{fo:test}
\end{align}
Multiply by $2\alpha_{wv}$ and sum. The three lemmas yield
\[
 \begin{aligned}
 (3S_H-3D+P)M
 &\le 3S_H M-D\mu^2\\
 &\quad+\frac{R}{12}\left(\frac6{\pi^2}\sum_H b r_j-\sum_I b c(r_j)
         +\frac6{\pi^2}\sum_C b(a_k-a_j)\right).
 \end{aligned}
\]
The quantity in parentheses is less than $K$. The program
\texttt{fourier} checks this using Machin's formula and alternating
Taylor sums to place $\pi$ between $3.14159265358$ and $3.14159265359$,
with square roots rounded down on the $2^{-60}$ grid. It also checks
\[
        0<K-P\le3Da_i,\qquad K\ge3Dc_i.
\]
We have thus obtained the following inequality for arbitrary lattices,
subject to~\eqref{fo:test},
\[
 12D\mu^2\le(3D-P)\,12M+KR,\qquad
 \Delta\le E+\frac{K-P}{3D}(n+E)-\frac K{3D}(E+\tau).
\]
Since $n+E\ge0$, the rounded constants in Proposition~\ref{prop:fourier}
follow whenever $E+\tau\ge0$.

\paragraph{A finite set of phases.}
The test is diagonal in the squared coefficients $u_h^2$.
Put $x=e^{-dh^2/d_0}$ and $\phi=h\theta_v$. We use the identity
\begin{align*}
 &(1-k/q)\cos(k\phi)+(k/q)\cos((q-k)\phi)\\
 &\hspace{9mm}=\sum_{m=0}^{q-1} L_q(\phi-\phi_m)\cos(k\phi_m),
 \qquad
 \phi_m=\frac{2\pi m}{q},\quad
 L_q(t)=\frac{1}{q^2}\left|\sum_{\ell=0}^{q-1} e^{i\ell t}\right|^2 .
\end{align*}
Indeed expanding the square and summing the roots of unity leaves
the frequencies $k$ and $k-q$ for the complex exponential, with
multiplicities $q-k$ and $k$. Taking real parts gives the identity.
For $k=0$ the same calculation shows that the nonnegative weights
$L_q(\phi-\phi_m)$ sum to one. Hence every coefficient in the
averaged test is a convex combination of values at these $q$ phases.
By symmetry only $0\le m\le\lfloor q/2\rfloor$ are needed.

Set $B=3D-2S_H-\sum_I b-P$. After subtracting the right side
of~\eqref{fo:test}, a lower bound for the coefficient at $\phi_m$ is
\[
 B+2\sum_H b x^j\cos(k\phi_m)+\sum_I b E_j x^j
 +\mathbf1_{\{w=v\}}\sum_C b(\mathbf1_{\{k=h\}}-\mathbf1_{\{j=h\}}).
\]
When $w=v$, take $E_j=1$. Here $d=1$, and we check each
$1\le h<h_0$ separately, enclosing $x=e^{-h^2/d_0}$ in a short
interval. For $h\ge h_0$ the last sum vanishes and it suffices to
check $0\le x\le e^{-h_0^2/d_0}$. For $w\ne v$,
check $0\le x\le e^{-1/d_0}$ and replace $E_j$ permanently by a
positive lower bound on $e^{3j/(4d_0)}$, since
$e^{-r_j\beta_{wv}h^2}=x^je^{3jh^2/(4d_0)}$.

\paragraph{Exact check.}
Use $S=2^{60}$ and round interval endpoints outwards to multiples of
$1/S$. Exponential enclosures use the Taylor sum through degree $33$
with error at most $2\cdot3^{34}/34!$ for arguments of absolute value
at most three, by geometric summation of the tail. For every row,
$h_0^2/d_0<3$ and $j\le d_0$ in list \texttt{I}.

To evaluate $\cos(k\phi_m)$, reduce $km$ modulo $q$ and reflect
into $[0,q/2]$. We approximate $\pi$ by the rational number
\[
           \pi_0=3.141592653589793238462643383279 .
\]
 Machin's formula and the alternating series for
the arctangent give $0<\pi-\pi_0<10^{-30}$. The cosine polynomial
through degree $36$, also the Taylor polynomial through degree $37$,
thus gives an error at most $\pi^{38}/38!+10^{-30}<1/S$.
Rounding down to the grid gives an error below $2/S$.
For $x^j$ use repeated squaring with each multiplication rounded down.
The error is at most $(j-1)/S$, since factors lie in $[0,1]$ and
the errors add. Subtract $2b(j+2)/S$ per oscillating term to cover
the errors in both factors, allowing signs of either kind.
Round the constant and the remaining sums down.

On an interval $[x_0,x_1]$ of length $a$ the error of linear
interpolation for a term $c x^j$, $j\ge2$, is at most
\[
  \frac{a^2}{8}|c|j(j-1)x_1^{j-2}
\]
by the two-point interpolation remainder. Bound the absolute
cosines by one and $x_1^{j-2}$ by its rounded value plus $j/S$.
Round the total error up. For each phase the interval passes if
both endpoint lower bounds dominate this error. Otherwise bisect
the interval at its midpoint rounded down to the grid. All intervals
pass after subdivision. The table gives the total numbers of final
intervals summed over the distinct phases tested. This proves
\eqref{fo:test} and hence Proposition~\ref{prop:fourier}.\hfill\(\square\)

\paragraph{Why the certificate has a positive error.}
For a fixed choice of these tests one necessarily has \(K>P\).
Take the lattice \(\Z\) and \(y=1/2\), for which \(T=1\) and
\(12M=4\mu^2=R=1\). The representative in the fractional translation
test is a sum of bounded terms and \(-G\). For every positive variance
there is positive probability that its absolute value exceeds \(1/2\).
Consequently this test is strict. At least one such test has positive
weight, so summing the inequalities gives \(3D<3D-P+K\).
This explains the term $a_i n$ in~\eqref{eq:combined}.

\subsection{An estimate for small moment excess}\label{sec:small}
The fixed tests have positive errors $a_i$. We now vary the Gaussian
variance with the translation. A parameter $\varepsilon$ gives a
coefficient of order $\varepsilon$ on $\tau$ at a cost of order
$\varepsilon^3$ on the cube.

\begin{proposition}\label{prop:small}
Suppose $E\ge0$ and $\Delta+vE\ge0$ for some $0\le v\le 1/30$.
Then for every $0<\varepsilon\le0.007$,
\begin{equation}\label{eq:alllocal}
 \frac{\tau}{n}\le\frac{\varepsilon^2}{34}+
                \frac{7}{2\varepsilon}\frac E n .
\end{equation}
\end{proposition}

Put $e_0=0.007$, $\theta=2\pi x$ and use the coefficients
\[
 r=\left(\tfrac12,-\tfrac67,\tfrac{129}{98},-2\right),
 \qquad k=\left(0,\tfrac97,0,7\right).
\]
For $x\in\R/\Z$ set
\[
 h=2\sum_{j=1}^4 r_j\varepsilon^j(1-\cos j\theta),\qquad
 K=1+2\sum_{j=1}^4 k_j\varepsilon^j\cos j\theta,\qquad
 F_d=\frac{K}{(1+(d-1)h/7)^7}\quad(d\ge0).
\]
We need a lower bound for the Fourier coefficients when $d\ge1$,
and three scalar estimates at $d=0$. Write
\[
 Y=F_0,\quad Z_0=-\left.\partial_d F_d\right|_{d=0}
       =\frac{hK}{(1-h/7)^8},\quad
 S=\widehat Y(0),\quad Z_*=\widehat Z_0(0),\quad
 J=Z_*+\sum_{m\ne0}\frac{\widehat Y(m)}{m^2}.
\]

\begin{lemma}\label{le:kernel}
For $0<\varepsilon\le e_0$ we have $0\le h<7$, $K>0$ and
$\widehat F_d(m)\ge-0.0015\varepsilon^3$ for all $m\in\Z$, $d\ge1$.
Moreover,
\begin{equation}\label{eq:kernelints}
 S<1.008,\qquad |Z_*-\varepsilon|<0.001\varepsilon,\qquad
 |J|<0.023\varepsilon^3 .
\end{equation}
\end{lemma}
\begin{proof}
Since $1-\cos j\theta\le j^2(1-\cos\theta)$ and
$2\sum_{j=2}^4 j^2|r_j|e_0^{j-1}<0.051$, we have
$0.949\varepsilon(1-\cos\theta)\le h\le1.051\varepsilon(1-\cos\theta)$.
Also $|K-1|<0.00013$.

For $d\ge1$ put $B=1+(d-1)\widehat h(0)/7$ and $z=(d-1)/B$.
Then $B\ge1$ and
\[
 F_d=B^{-7}G,\qquad G=K(1-A)^{-7},\qquad
 A=\frac{2z}7\sum_{j=1}^4 r_j\varepsilon^j\cos j\theta .
\]
It suffices to bound the coefficients of $G$. The choice of $r,k$
makes the leading coefficient $[\varepsilon^m]\widehat G(m)$ vanish
to second order at $z=m^2-1$ for $m=2,3$. For example, at $m=2$
it is $(z-3)^2/7$. We verify the bounds for all frequencies below.

\paragraph{Large $z$.}
For $z\ge96$ set $u=2\varepsilon\cos\theta$, $a=24/7$ and
$D(u)=(7/z)(1-A)$. Expanding the four cosines gives
\[
 D(u)=\tfrac7z-\tfrac{12}{7}\varepsilon^2+4\varepsilon^4
 +(-\tfrac12+\tfrac{387}{98}\varepsilon^2)u
 +(\tfrac67-8\varepsilon^2)u^2-\tfrac{129}{98}u^3+2u^4 .
\]
Every nonconstant coefficient of $D(u)/(1-au)$ is nonpositive.
Indeed, writing $D(u)=\sum d_i u^i$, the first coefficient is
$a d_0+d_1\le-1/4$ since $7a/96=1/4$ and
$12a/7-4ae_0^2>387/98$. The second is at most $-a/4+6/7=0$,
the third at most $-129/98$, and the fourth at most $2-129a/98<0$.
Thereafter the coefficients are multiplied by $a$.
At $u=2\varepsilon$ we have $D(u)=7/(zB)>0$ and $au<1$.
Hence the quotient has positive constant term, strictly larger than
the sum of the absolute values of its other terms there. Its reciprocal
therefore has an absolutely convergent series with nonnegative
coefficients on $|u|\le2\varepsilon$, by geometric expansion.
Multiplication by $(1-au)^{-1}$ gives the same property for $1/D$.
Both $u$ and $K$ have nonnegative Fourier coefficients, so $G$ does too.

\paragraph{One recurrence for all remaining estimates.}
Expand $G$ for $0\le z\le96$, and also $Y,Z_0$, in
$y=\varepsilon/e_0$ through degree $N=18$. Use
$2\cos(j\theta)=w^j+w^{-j}$ with $w=e^{i\theta}$. For
$P=(1-L)^{-p}$, $L=A$ or $h/7$, write subscripts for powers of $y$.
Comparing coefficients in $(1-L)P'=pL'P$ gives
\[
 P_0=1,\qquad nP_n=\sum_{j=1}^{\min(4,n)}
                    (n+(p-1)j)L_jP_{n-j}.
\]
Use $(L,p)=(A,7),(h/7,7),(h/7,8)$ and multiply by $K,K,hK$,
respectively. Keep degrees through $N$.

To bound the tails, sum the absolute values of the coefficients in
$w,y$ with $y$ set to $6$. At $a=6e_0$ we have
\[
 U=\tfrac{192}7\sum_j|r_j|a^j<0.63,\qquad
 V=1+2\sum_j k_ja^j<1.01 .
\]
These bound the sums for $A$ and $K$, while the sum for $h$ is at
most $7U/48<1$. Thus each of the three expansions has absolute sum
at most $1.01/(0.37)^8$ by the binomial series. For $0\le y\le1$,
the error in any Fourier coefficient, or in $S,Z_*,J$, is at most
\[
 \frac{2.02}{(0.37)^8}(y/6)^{19}
      \le \delta y^3,\qquad \delta=0.00005 e_0^3.
\]
The factor two covers the two series in $J$, where $1/m^2\le1$.

For the truncations $S_N,Z_N,J_N$ of $S,Z_*,J$, denote by $\|\,\cdot\,\|_1$
the sum of absolute coefficients in $y$. The recurrence gives
$Z_N=e_0y+O(y^2)$, $J_N=O(y^4)$ and
\[
 \|S_N\|_1+\delta<1.008,\qquad
 \|Z_N-e_0y\|_1+\delta<0.001e_0,\qquad
 \|J_N\|_1+\delta<0.023e_0^3.
\]
This proves~\eqref{eq:kernelints} by the orders of vanishing at zero.

For $G$ the mean is positive. Each power $y^j$ involves only
frequencies $|m|\le j$ and powers of $z$ through $j$, so the tail
bound suffices for $|m|>N$. For $1\le m\le N$ add
$0.001\varepsilon^3$ to the truncated
coefficient at $m$ and write the result as $\sum_{j=0}^N f_j(z)y^j$.
The degree-$N$ Bernstein coefficients of $f_j$ on $[0,96]$ are
\[
 b_{ij}=\sum_{l=0}^i \frac{\binom il}{\binom Nl}\,96^l[z^l]f_j(z).
\]
Indeed, for $z=96t$ the binomial theorem gives
$f_j(z)=\sum_i b_{ij}\binom Ni t^i(1-t)^{N-i}$.
Accept an interval if $\sum_{j=0}^s b_{ij}\ge0$ for all $i,s$.
This suffices by summation by parts in $y$ and positivity of the
Bernstein basis on the interior. Otherwise bisect by repeated
adjacent averaging of each column. Reading the two edges of the
triangle from the original endpoints to the apex gives the coefficients
on the two halves, the second list in reverse order. This follows by
substituting $t/2$ and $(1+t)/2$ in the binomial expansion.
The first six frequencies
require respectively $1,6,9,4,4,2$ intervals, and each higher
frequency through $18$ requires one. The maximum depth is eight.
The script \texttt{kernel.py} checks these rational calculations.
Adding the tail and using evenness proves the lemma.\qed
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Take $X$ with the gamma density $7^7 t^6 e^{-7t}/6!$ on $t>0$.
Set $r=Xh(x)$ and $W=K(x)e^r$. Integration gives
\[
 \E[We^{-dr}]=F_d(x),\qquad \E W=Y(x),\qquad \E[rW]=Z_0(x).
\]
In Lemma~\ref{lem:trans} replace $k/q$ by $x\in(0,1)$, which is valid
by the same proof. Multiply by $W$, average over $X$ and integrate
against $2(1-x)\,dx$. By symmetry the constant, covering and variance terms
have respective weights $S,D,Z_*$, where $D=\int_0^1 s(x)Y(x)\,dx$
and $s(x)=4x(1-x)$.

At a nonzero frequency $w\in L^*$ put $d=T[w]\ge1$ and
$\xi=2\langle w,y\rangle$, with $y$ now the deepest displacement.
Let $f(x)=e^{2\pi i\xi x}$ on $[0,1)$, viewed in
$L^2(\R/\Z)$. Evenness and Parseval give
\begin{align*}
 \int_0^1 2(1-x)F_d(x)\cos(2\pi\xi x)\,dx
 &=\int_0^1\!\int_0^1 F_d(x-y)\overline{f(x)} f(y)\,dy\,dx\\
 &=\sum_{m\in\Z}\widehat F_d(m)|\widehat f(m)|^2
 \ge -0.0015\varepsilon^3.
\end{align*}
Indeed the difference of two uniform variables has density $1-|x|$
on $[-1,1]$, and $\sum_m|\widehat f(m)|^2=1$ even for nonintegral $\xi$.
The original sum over lattice frequencies can be integrated
termwise by summability of the squared coefficients and integrability
of $W$. The averaged left side is therefore at least
$(S-0.003\varepsilon^3)M$, giving
\[
 12D\mu^2\le (2S+0.003\varepsilon^3)\,12M+C R,\qquad C=6Z_*/\pi^2.
\]
The mean of $2-3s(x)$ is zero and its Fourier coefficient at $m\ne0$
is $6/(\pi^2m^2)$ by two integrations by parts. Hence
\begin{equation}\label{eq:kernelgap}
 C+2S-3D=6J/\pi^2 .
\end{equation}
Substitute $4\mu^2=n+\Delta$, $12M=n+E$ and $R=n-\tau$. Since
$\Delta\ge-vE$,
\[
 C\tau\le(6J/\pi^2+0.003\varepsilon^3)n+
          (2S+0.003\varepsilon^3+3Dv)E .
\]
Now $D\le S$ since $s(x)\le1$ and $Y>0$, while
$C\ge 6\cdot0.999\varepsilon/\pi^2$ by~\eqref{eq:kernelints}.
Divide by $Cn$ and use $v\le1/30$ and $\pi<3.142$ to
get~\eqref{eq:alllocal}, since
\[
 \frac{0.023+0.003\pi^2/6}{0.999}<\frac1{34},\qquad
 \frac{(2.1\cdot1.008+0.003e_0^3)\pi^2}{6\cdot0.999}<\frac72 .
 \qquad\qed
\]
\end{proof}

\section{Induction on a weighted sum of radius and mean}\label{sec:contacts}
We prove Theorem~\ref{thm:main} using
Propositions~\ref{prop:fourier}, \ref{prop:small} and~\ref{prop:mom}.

\subsection{A first failure of the weighted inequality}
Call an orthogonal image of $\Z^n$ cubic. We will construct a compact
family of pairs $(v,Q)$, the same in every rank, with
\[
           0.0001\le v\le1/4,\qquad 0\le Q\le0.00005 .
\]
The family includes $(0.0001,0)$. We claim that every noncubic stable
lattice satisfies the strict inequality
\[
                  \Delta+vE<(n-1)Q
\]
for every pair in the family. Suppose otherwise. In the least failing
rank $n\ge2$, maximize $\Delta+vE-(n-1)Q$ over stable lattices and
pairs. Compactness gives a maximum. Indeed $M$ is continuous by
Lemma~\ref{lem:compact}, and for $\mu$ one can use a fixed compact
set of targets in basis coordinates with locally only finitely many
competing sites. We can choose a noncubic maximizer $L$ since cubic
lattices give at most zero.

Fix the maximizing pair $(v,Q)$. Then $L$
maximizes $4\mu^2+12vM$, and
\begin{equation}\label{ct:active}
 4\mu^2+12vM\ge (1+v)n+(n-1)Q .
\end{equation}
The same pair is available in every lower rank $j$. Thus by induction
\begin{equation}\label{ct:lower}
 4\mu^2+12vM\le (1+v)j+(j-1)Q
\end{equation}
for every stable lattice of rank $j<n$, strictly for noncubic lattices.

A nonzero proper section of covolume one would give two stable
factors. By Lemma~\ref{lem:round} and~\eqref{ct:lower},
\[
 (1+v)n+(n-1)Q\le4\mu^2+12vM\le(1+v)n+(n-2)Q .
\]
This forces $Q=0$ and both factors to be cubic. Since $v>0$ there
is equality in the moment inequality, making $L$ an orthogonal
sum of cubic lattices. Hence all proper stability constraints are strict.

\paragraph{Bounds at a first failure.}
Let the shortest nonzero dual vector have squared length $1+\delta$.
Strict stability gives $\delta>0$, so $I/(1+\delta)$ is feasible
and $y=\tau/n\ge\delta/(1+\delta)>0$. We must have $E>0$.
Indeed, otherwise $\Delta\le E$ and~\eqref{ct:active} force
$\Delta=E=0$. Proposition~\ref{prop:small} with $v=0$ would then
give $y\le\varepsilon^2/34$ for arbitrarily small $\varepsilon>0$.

Put $x=E/(n-1)$. Optimality against $(0.0001,0)$ gives
$vx-Q\ge0.0001x>0$. By~\eqref{eq:combined},
\begin{equation}\label{ct:s}
 \frac{\delta}{1+\delta}\le y\le
 \frac{a_i+(b_i+v)E/n-(n-1)Q/n}{c_i}
 \le\frac{a_i+(b_i+v)x-Q}{c_i}.
\end{equation}
For the third row $c_3>\lambda(b_3+1/4)$. Substituting
$\tau>19.5+E/\lambda$ into the middle bound gives
\[
 n>19.5c_3/a_3>30\,000,\qquad
 \delta\le\frac{a_3}{c_3-\lambda(b_3+1/4)-a_3}<0.03.
\]
Also $ny>19.5+(n-1)x/\lambda$ and $y\le1$, so
\begin{equation}\label{eq:allX}
              x<\lambda y .
\end{equation}

\subsection{An entropy bound for the induction cost}\label{ct:entropy}
Splitting into two factors leaves one intercept $Q$ to pay for
rescaling. Put $\beta=v/(1+v)\le1/5$ and define $h\ge0$ by
\begin{equation}\label{ct:cost}
 Q=0.5001(1+v)h^2+Qh .
\end{equation}
We will prove $h\le\delta$ and, whenever $\tau/n\le X\le0.015$,
\begin{equation}\label{ct:entropybound}
 h\le(1-\chi\beta)\frac{X}{1-X},\qquad
 \chi=\frac{2.9+2.3\beta}{2.4+8.5\beta}.
\end{equation}

\paragraph{Section estimates.}
Let $r$ be the least squared covolume of a nonzero proper section,
attained by exterior discreteness, and let $i,j$ be the ranks of
this section and its orthogonal quotient. Both are stable after
normalization. A proper section of rank $k<i$ retains squared
covolume at least $r^{1-k/i}$. A proper section of the quotient has
squared covolume at least one even before normalization, by lifting.
By~\eqref{ct:active}, successive rounding and~\eqref{ct:lower},
\[
 (1+v)n+(n-1)Q
 \le (1+v)(i r^{1/i}+j r^{-1/j})+(n-2+r-1)Q ,
\]
using $i(r^{1/i}-1)\le r-1$. The sum in parentheses has derivative
zero at one and second derivative at most $1/i+1/j\le1+1/(n-1)$
for $r\ge1$. Since $n>30\,000$, comparison with~\eqref{ct:cost}
gives $h\le r-1\le\delta$. Now let $\tau/n\le X\le0.015$, so that
$h\le X/(1-X)<d=1/65$ by~\eqref{ct:s}.

For primitive $z\in L^*$ put $s=\|z\|^2=1+t$ and $\gamma=C[z]-1$,
where $C=12\E ZZ^{\mathsf T}$ for $Z$ uniform on the Voronoi cell.
Then $t\ge h$ and $\gamma\ge0$. We claim
\begin{equation}\label{ct:twocaps}
 \beta\gamma\le t(t-h),\qquad \beta(1+\gamma)\le1.0001s.
\end{equation}
Filter $L\cap z^\perp$ as in~\eqref{eq:filt}. Writing $m=n-2$ here, irrespective of the number of factors,
\[
 U\le m((1+h)^{1/m}-1)+s/(1+h)-1
      \le0.5001h^2+t/(1+h).
\]
For a single factor the first bound is AM--GM. Otherwise the squared
scales, counted with multiplicity, have product $s$ and are at least
$(1+h)^{1/m}$ since the first factor has rank at most $m$ and
squared covolume at least $r$. Their sum is maximized by moving all
excess into one factor. For the second bound, the derivative of
$m((1+h)^{1/m}-1)-h/(1+h)$ is at most $(1+1/m)h$.
The scaled intercepts sum to at most $(n-2+U)Q\le(n-2+t)Q$.
By~\eqref{ct:active}, \eqref{ct:lower} and Lemma~\ref{lem:layer},
\[
 Q+v\gamma/s\le(1+v)(U+1/s-1)+tQ ,
 \qquad
 \beta\gamma\le\left(\frac{t}{1+h}+\frac{sQ}{1+v}\right)(t-h)
\]
where the second inequality uses~\eqref{ct:cost}. The parentheses
are at most $t$, since $sh\le(1+h)t$ and $0.5001(1+h)^2<1-h$.

The same rounding at a shortest dual vector gives
$\xi=(4\mu^2+v\,12M)/((1+v)n)\le1+\delta/n+Q<1.0001$.
Transport $L$ and a deepest target by $\exp(a(zz^{\mathsf T}-(s/n)I)/2)$,
admissible near zero by strict stability. Each active squared distance
has derivative at least $-s\mu^2/n$, and $12M$ has derivative
$C[z]-(s/n)12M$ by Lemma~\ref{lem:compact}. If $\beta C[z]>\xi s$,
every active site would give strictly positive derivative for the
objective $4\mu^2+v\,12M$, contradicting maximality since locally
only finitely many sites compete. This proves~\eqref{ct:twocaps}.

\paragraph{An integral inequality for the frame.}
Take weights $p_z$ from Lemma~\ref{px:variation} with penalty zero.
Write $s=\|z\|^2$, $c_z=p_zs$ and $e_z=z/\sqrt s$, so
$\sum_z c_z e_ze_z^{\mathsf T}=I$, $\sum_z c_z=n$ and $\sum_z p_z=n-\tau$.
For any positive continuous probability densities $f_z$ on $\R$,
\begin{equation}\label{eq:rankone}
 \int_{\R^n}\prod_z f_z(\ip{e_z}{x})^{c_z}\,dx\le1.
\end{equation}
We recall Barthe's transport argument for this form of the geometric
Brascamp--Lieb inequality~\cite{Barthe}. Let $T_z$ be the increasing map
matching the distribution functions of $f_z$ and the standard normal
density $\phi$. Then $f_z=\phi(T_z)T_z'$ and $T_z'>0$.
Evaluating each $T_z$ at $\ip{e_z}{x}$, put $T(x)=\sum_z c_z T_z e_z$.
Cauchy--Schwarz in the direction of $T$ gives
$\|T\|^2\le\sum_z c_z T_z^2$. Also
$DT=\sum_z c_zT_z'e_ze_z^{\mathsf T}\succ0$, so $T$ is injective
by strict monotonicity on lines. For each unit eigenvector $u$,
\[
 \log\ip{u}{DTu}\ge\sum_z c_z\ip{e_z}{u}^2\log T_z'
\]
by Jensen. Summing over the eigenbasis bounds the integrand
in~\eqref{eq:rankone} by $(2\pi)^{-n/2}e^{-\|T\|^2/2}\det DT$.
Changing variables proves~\eqref{eq:rankone}.

\paragraph{Two scalar densities.}
For each $z$ put $X_z=\ip{z}{Z}$ and define
\[
 2H_z=\min\{(22/21)\sqrt\gamma,\ \log(1.43(1+\gamma))\}.
\]
We claim that
\[
                 0\le\sum_z p_zs(2H_z-\log s).
\]
Indeed, apply~\eqref{eq:rankone} with $f_z(u)=\sqrt s\,g_z(\sqrt s\,u)$
and restrict the integral to the Voronoi cell of volume one.
Jensen's inequality for the logarithm gives the claim with $H_z$
replaced by $-\E\log g_z(X_z)$. It suffices to make the latter
at most $H_z+\epsilon$ for each $z$ and let $\epsilon\downarrow0$.

A Gaussian of variance $(1+\gamma)/12$ gives the logarithmic bound,
since $\pi e/6<1.43$. For the other bound take
\[
 g(x)=\frac{e^{-ax^2}}{\sum_{j\in\Z}e^{-a(x+j)^2}},\qquad a>0.
\]
This is continuous by local uniform convergence and integrates to one
since its integer translates sum to one. The centered residue of $X_z$
is uniform, so
\[
 -\E\log g(X_z)\le a\gamma/12+
 \int_{-1/2}^{1/2}\log\sum_{j\in\Z}e^{-a(j^2+2ju)}\,du
 \le a\gamma/12+\frac{(22/7)^2}{12a}.
\]
For the last step bound the sum by the product of
$1+e^{-a(2j-1\pm2u)}$ over $j\ge1$ and both signs. Each summand
occurs by selecting an initial segment of factors of one sign.
Integrating the log of the product gives
$a^{-1}\int_0^\infty\log(1+e^{-x})\,dx$, at most
$a^{-1}\sum_{j=1}^{31}(-1)^{j+1}/j^2$ by the alternating series.
This is below $(22/7)^2/(12a)$. Minimize over $a$, taking $a\to\infty$
if $\gamma=0$.

\paragraph{A scalar comparison.}
Put $A=1.1-2.3\beta$, $N=4-A$ and $K=2.4+8.5\beta$, so $\chi=N/K$.
We show
\[
 \beta\big(\gamma+3s(2H_z-\log s)+(3-A)t\big)\le K(t-h).
\]
For $t=h$ use~\eqref{ct:twocaps} and $s\log s\ge t$. Otherwise
divide by $t-h$. With $w=\sqrt{\beta t/(t-h)}$, the first entropy
bound, \eqref{ct:twocaps} and $s\log s\ge t$ give at most
\[
 t+(22/7)s w-Aw^2 .
\]
For $t\le u=1/50$, maximizing in $w$ gives at most
$u+(22/7)^2(1+u)^2/(4A)<u+2.57/A<K$. Indeed $(K-u)A$ is concave
in $\beta$ and exceeds $2.57$ at both endpoints $0,1/5$.
For $u\le t\le1$ drop the quadratic term to get $1+6.7\sqrt\beta$,
since $(1+t)^2t/(t-d)$ is convex and at both endpoints its product
with $(22/7)^2$ is below $6.7^2$. This gives a bound below $K$ by
$6.7^2<4\cdot1.4\cdot8.5$.

For $t\ge1$, the tangent at eleven gives $\log y\le1.4+y/11$.
The second entropy bound thus gives a numerator at most
$1.39\beta\gamma+\beta(4.59+Bt)$ with $B=7.2-A$. Put
$T=3/2$. By the two bounds in~\eqref{ct:twocaps} the
quotient is bounded respectively by
\[
 G(t)=1.39t+\frac{\beta(4.59+Bt)}{t-d}\quad(1\le t\le T),\qquad
 J(t)=\frac{1.391(1+t)+\beta(3.2+Bt)}{t-d}\quad(t\ge T).
\]
Here $G$ is convex and $J$ decreasing in $t$. It suffices to check
$G(1),G(T),J(T)<K$ at $\beta=0,1/5$, since the three left sides
are convex in $\beta$ and $K$ is affine. At these endpoints the three
values are respectively below $2.35$ and $4.1$, by substitution.

Finally the sums of $1,t,\gamma$ with weights $p_z$ are
$n-\tau,\tau,E+\tau$. Summing the scalar bound and using the frame
entropy inequality and $E>0$ gives $N\beta\tau\le K(\tau-h(n-\tau))$.
Hence $h\le(1-\chi\beta)\tau/(n-\tau)$, proving~\eqref{ct:entropybound}.

\subsection{Choosing the weights and completing the proof}
We now specify the family. Use the parameter $t=\sqrt h$ and write
\[
 G(t)=\frac{0.5001\,t^4}{1-t^2},\qquad Q=(1+v)G(t),\qquad
 Y=\frac{t^2}{t^2+1-\chi\beta},\qquad \beta=\frac v{1+v}.
\]
Thus~\eqref{ct:cost} holds identically. For $0\le t\le0.074$ and
$0\le\beta\le1/5$ we have $0.8\le\chi\le1.21$, so $Y<0.015$. At a maximizing pair we must
have $y\ge Y$. Indeed, if $y\le0.015$, apply~\eqref{ct:entropybound}
with $X=y$ and rearrange.

\paragraph{Starting at zero.}
For $0\le t\le0.002$ take $v=0.0001+13t/4$. Here $Y\ge t^2$ since
$\chi\beta\ge0.8\beta>t^2$. If the maximizing pair lies
on this arc with $t>0$, Proposition~\ref{prop:small} applies since
$v<1/30$ and $\Delta+vE\ge0$. Taking $\varepsilon=3t$ gives
\[
 t^2\le y\le 9t^2/34+7x/(6t),\qquad x\ge75t^3/119 .
\]
Along this arc $Q'(t)<2.03t^3$ for $t>0$, since
$G'(t)\le2.001t^3$, $G(t)\le0.0011t^3$ and $v<0.008$.
Hence $(vx-Q)'=13x/4-Q'(t)>0$ at the proposed maximizer.
At $t=0$ this derivative is positive as well since $x>0$.
Only the right endpoint can remain.

\paragraph{Moving to the next weight.}
Starting at that endpoint, take $500$ steps of size $1/7000$ in $t$. To see how to choose the next slope, observe that
a maximizing pair requires
\[
 x\ge B:=\max_i\frac{c_iY-a_i+Q}{b_i+v}
\]
by~\eqref{ct:s}. When $v\le1/30$, include
$(Y-0.007^2/34)/500$ in this maximum by
Proposition~\ref{prop:small} at $\varepsilon=0.007$.
Put $g=G(t+1/7000)$. At every step $B>g$. If we increase $v$
by $s$, the gain in $vx-Q$ is
\[
              s(x-g)-(1+v)g+Q .
\]
Choose $s$ to be the least multiple of $10^{-8}$ strictly above
$((1+v)g-Q)/(B-g)$. Then $s>0$ and the gain is strictly positive.
Thus none of the pairs with a successor can maximize.

The program \texttt{slopes} checks the following calculation with exact fractions. Start at $(t,v)=(0.002,0.0066)$.
At each of the $500$ steps compute $Q,Y,B,g$ as above, check $B>g$,
and replace $(t,v)$ by $(t+1/7000,v+s)$. All slopes are at most
$1/4$ and all $Q$ are at most $0.00005$. The last slope is
$0.24998672$. At the last pair we have
\[
        \big(c_3-\lambda(b_3+v)\big)B>\lambda(a_3-Q).
\]
But $x\ge B$, whereas~\eqref{ct:s} and~\eqref{eq:allX} give
$(c_3-\lambda(b_3+v))x<\lambda(a_3-Q)$. This excludes the last pair.

We have proved the strict inequality for every pair on every
noncubic stable lattice. Taking $(v,Q)=(0.0001,0)$ gives
\eqref{eq:mixed} with the claimed equality case. Since
$1.0001\Delta\le\Delta+0.0001E$ by Lemma~\ref{lem:rigid},
Theorem~\ref{thm:main} follows.\hfill$\square$

\subsection{A quantitative consequence}
The same argument also bounds the loss in covering radius in terms
of the dual invariant alone.

\begin{corollary}
Every stable lattice satisfies
\[
     \frac{4\mu^2}{n}\le 1-2\cdot10^{-7}
                         \left(1-\frac Rn\right)^{3/2}.
\]
\end{corollary}
\begin{proof}
Put $y=\tau/n\in[0,1]$. Theorem~\ref{thm:main} covers $y=0$.
Assume $y>0$.
Choose $\varepsilon=0.007\sqrt y$ and use the integrated translation
inequality in the proof of Proposition~\ref{prop:small} before any
sign assumption on $E$ or $\Delta$. With the notation there,
\[
 C\tau\le(6J/\pi^2+0.003\varepsilon^3)n+
          (2S+0.003\varepsilon^3)E-3D\Delta .
\]
Now $E\le-10^4\Delta$ by~\eqref{eq:mixed} and $\Delta\le0$.
Using~\eqref{eq:kernelints}, $D\le S$ and $C\ge0.607\varepsilon$ gives
\[
  0.607\varepsilon y\le0.019\varepsilon^3+20\,200(-\Delta/n).
\]
The result follows since
$0.607\cdot0.007-0.019\cdot0.007^3>20\,200\cdot2\cdot10^{-7}$.\qed
\end{proof}

\section{A uniform bound on the second moment}\label{tr:sec}

\begingroup

For a convex body $K\subset\R^n$, $n\ge1$, write
\[
  L_K=\frac{\big(\det\Cov(X)\big)^{1/(2n)}}{\vol(K)^{1/n}},
     \qquad X\sim\operatorname{unif}(K).
\]
The cube has \(L_K=1/\sqrt{12}\). As observed by Regev and
Stephens-Davidowitz~\cite[Theorem~6.7 and the discussion following it]{RSD},
the bound \(L_K\le1/\sqrt{12}\) for all centrally symmetric convex
bodies would imply \(12M\le n\) for all stable lattices. OpenAI's
simplex inequality~\cite[Theorem~1.1]{OAI} concerns the maximum over
all convex bodies. The simplex constant tends to \(1/e>1/\sqrt{12}\).
Kipp and Milman~\cite{KM} credit that work for the use of a Gaussian
source in the transport argument. We use symmetry to obtain the
following explicit estimate for the induction.

\begin{theorem}\label{tr:main}
Put $c=0.688279$ and $B=(6/\pi)\exp(2c-2)$, so $1.0238<B<1.02387$. Then
\[
              12L_K^2\le B\quad(K=-K),\qquad
              12M(L)\le B n\quad(L\ \text{stable}).
\]
For $K=-K$, $C\succeq tI$ and $t\ge0$, let $\nu_C$ have density
proportional to $\mathbf1_K(x)\exp(-x^{\mathsf T}Cx)$. Writing
$D_C=\Cov(\nu_C)$, $\mathcal H$ for differential entropy and
$\eta=0.1813$, we have
\begin{equation}\label{tilt:entropy}
 \mathcal H(\nu_C)-\tfrac12\log\det D_C
 \ \ge\ n\big(\tfrac12\log(2\pi)+1-c\big)+2\eta t\,\tr D_C .
\end{equation}
\end{theorem}

We test the Gaussian transport identity of Kipp and Milman~\cite{KM}
with a function of the derivative matrix, extending the argument of
Klartag, Ordentlich and Weiss~\cite[Appendix~A]{KOW}. We bound the
variance in each eigendirection of the mean derivative before applying
Hadamard's inequality. This reduces the choice of test function to a
scalar inequality with one parameter.

\subsection{Testing the transport identity}

Let $\nu$ have smooth even density $e^{-V}$ with
$0<\alpha I\preceq\nabla^2V\preceq\beta I<\infty$.
Write $\mathcal T$ for the Brenier map from standard Gaussian
measure $\gamma$ to $\nu$ and $\tau=D\mathcal T$. Expectations are
under $\gamma$ unless otherwise specified. By the classical results
recalled in~\cite[Section~2]{KM}, the map is a smooth diffeomorphism,
unique as a gradient of a convex function. Hence $\mathcal T$ is odd
and $\tau$ is even. Caffarelli's contraction theorem in both directions
gives $\beta^{-1/2}I\preceq\tau\preceq\alpha^{-1/2}I$.

Put $\LL g=-\tr(\tau^{-1}\nabla^2g)+\ip{\nabla V(\mathcal T)}{\nabla g}$.
For compactly supported $f\in C^1$ and smooth $g$ the identities we need are
\begin{align}
  I&=P+Q+\LL\tau,\qquad P=\tau(\nabla^2 V\circ \mathcal T)\tau\succeq0,\label{tr:identity}\\
  Q_{ij}&=\tr(\tau^{-1}\partial_i\tau\,\tau^{-1}\partial_j\tau),\qquad
 \E f\LL g=\E\ip{\nabla f}{\tau^{-1}\nabla g}.\nonumber
\end{align}
Here $Q$ is the Gram matrix of $\tau^{-1/2}(\partial_i\tau)\tau^{-1/2}$
in the Hilbert--Schmidt inner product, so $Q\succeq0$.
To see the identity, differentiate $\log\det\tau=V(\mathcal T)-\|x\|^2/2+\mathrm{const}$ twice. In entry $ij$ the two second derivatives are
\[
  \tr(\tau^{-1}\nabla^2\tau_{ij})-Q_{ij}
  =P_{ij}+\ip{\nabla V(\mathcal T)}{\nabla\tau_{ij}}-\delta_{ij}
\]
by symmetry of the derivatives of the convex potential. For the integration
formula, change variables to $y=\mathcal T(x)$ and integrate the divergence
of $W\circ\mathcal T^{-1}$ against $e^{-V(y)}$. This gives
\begin{equation}\label{tr:parts}
 \E\tr(\tau^{-1}DW)=\E\ip{\nabla V(\mathcal T)}{W}
\end{equation}
for any $C^1$ vector field $W$ with bounded derivative. The field grows
at most linearly, $D\mathcal T^{-1}$ is bounded and $e^{-V}$ has
Gaussian tails, so the boundary integral vanishes. Taking $W=f\nabla g$
gives the second identity.

To justify unbounded supports, let $\phi_R$ be a smooth cutoff between
zero and one, equal to one on the ball of radius $R$, zero outside the
ball of radius $2R$, with $\|\nabla\phi_R\|\le C/R$. Test the identity
against $\phi_R^2\tau$, dropping the nonnegative pairings with $P,Q$.
With $|\cdot|_{\tau^{-1}}$ acting on gradient indices and squared norms
summed over entries, Cauchy--Schwarz gives
\[
 J_R:=\E\phi_R^2|\nabla\tau|_{\tau^{-1}}^2
 \le\E\tr\tau+2\sqrt{J_R}
      \big(\E\|\tau\|_{\HS}^2|\nabla\phi_R|_{\tau^{-1}}^2\big)^{1/2}.
\]
Thus $J_R$ is bounded for $R\ge1$ and $\nabla\tau\in L^2(\gamma)$ by
Fatou's lemma. We may now test with any $C^1$ function of $\tau$.
Indeed, the function and its matrix derivative are bounded on the
compact spectral range. Inserting $\phi_R$ and passing to the limit,
the term containing $\nabla\phi_R$ vanishes by Cauchy--Schwarz.
All other terms after integration by parts are bounded by a constant
times $1+\|\nabla\tau\|_{\HS}^2$.

We need two Gaussian variance bounds. For $f$ of class $C^1$ with
$f,\nabla f\in L^2(\gamma)$,
\begin{equation}\label{tr:parity}
 \Var f\le
 \begin{cases}
 \tfrac12\E\|\nabla f\|^2 & (f\text{ even}),\\
 \tfrac13\E\|\nabla f\|^2+\tfrac23\|\E\nabla f\|^2 & (f\text{ odd}).
 \end{cases}
\end{equation}
Here is a short proof. Start with smooth compactly supported $f$.
For independent standard Gaussians $X,Y$, put
$F_f(r)=\E f(X)f(rX+\sqrt{1-r^2}Y)$, $0\le r\le1$.
This is nonnegative, since an equivalent pair is
$\sqrt r Z+\sqrt{1-r}X,\sqrt r Z+\sqrt{1-r}Y$ with independent
standard Gaussian $Z$, and we can condition on $Z$.
Differentiating for $0<r<1$ and integrating by parts in $X,Y$ gives
$F_f'=\sum_i F_{\partial_i f}$, as the second derivatives cancel.
Thus every derivative extends continuously to the endpoints and is
nonnegative. In particular $F'_f(1)=\E\|\nabla f\|^2$ and
$F'_f(0)=\|\E\nabla f\|^2$. Writing $F=F_f$, Taylor's formula gives
\[
 F'(1)-k(F(1)-F(0))+
 \sum_{j=1}^{k-1}\frac{k-j}{j!}F^{(j)}(0)
 =\int_0^1\frac{r(1-r)^{k-1}}{(k-1)!}F^{(k+1)}(r)\,dr\ge0.
\]
Take $k=2$ for even $f$, when $F'(0)=0$, and $k=3$ for odd $f$,
when $F''(0)=0$. This gives~\eqref{tr:parity}. Multiplying by
smooth radial cutoffs as above and then mollifying with an even kernel
preserves parity and approximates $f,\nabla f$ in $L^2(\gamma)$.

The following lemma extends~\cite[Lemma~A.1]{KOW}. Their choice
$h(t)=a\log t+bt$, $a,b\ge0$, gives
$\theta(t)=a^2+abt+b^2t^2/3$.

\begin{lemma}\label{tr:test}
Let $h:(0,\infty)\to\R$ be $C^1$ with $th'(t)$ nonnegative and nondecreasing. Define
\[
       \theta(t)=\frac1t\int_0^t x^2 h'(x)^2\,dx.
\]
With the Hilbert--Schmidt norm and squared norms summed over derivative directions,
\[
 2\E\|h(\tau)-\E h(\tau)\|_{\HS}^2
       \le \E\|\nabla h(\tau)\|_{\HS}^2
\le \E\tr\big(\theta(\tau)(I-P)\big).
\]
\end{lemma}
\begin{proof}
The first bound follows from~\eqref{tr:parity} entrywise, since $h(\tau)$
is even. For the second, put $F(t)=t\theta(t)$. It is convex by hypothesis. For a function $g$ use $g[x,y]=(g(x)-g(y))/(x-y)$ with the derivative at coincident arguments. By the integral Cauchy--Schwarz inequality, using the factors $t h'(t)$ and $1/t$ on the interval between $x$ and $y$,
\begin{equation}\label{tr:div}
                       h[x,y]^2\le\frac{F[x,y]}{xy}.
\end{equation}
At a fixed point use orthonormal coordinates diagonalizing $\tau$, with eigenvalues $\lambda_i$, and write $C_{ijk}=\partial_k\tau_{ij}$. This tensor is symmetric since $\mathcal T$ is a gradient. For a $C^1$ scalar function $g$ one has $\partial_k g(\tau)_{ij}=g[\lambda_i,\lambda_j]C_{ijk}$, by the product rule for polynomials and $C^1$ approximation on the spectral interval. The integrand on the middle side of the lemma is therefore a sum of $C_{ijk}^2$ times $h[x,y]^2$, where $(x,y,z)=(\lambda_i,\lambda_j,\lambda_k)$.

Test~\eqref{tr:identity} by $\theta(\tau)$, keeping $P$ on the left.
By integration by parts $\E\tr(\theta(\tau)(I-P))$ equals the
expectation of the sum of $C_{ijk}^2$ times
\[
             \frac{\theta(z)}{xy}+\frac{\theta[x,y]}{z}.
\]
It suffices by symmetry to compare the cyclic sums of these coefficients and those in~\eqref{tr:div}. For three distinct positive arguments, direct expansion gives
\[
 \begin{aligned}
 &xyz\sum_{\rm cyc}\left(\frac{\theta(z)}{xy}
       +\frac{\theta[x,y]}{z}-\frac{F[x,y]}{xy}\right)\\
 &\qquad=(x^2+y^2+z^2-xy-yz-zx)\frac{F[x,y]-F[y,z]}{x-z}.
 \end{aligned}
\]
This is nonnegative by convexity. The left side is continuous, so repeated eigenvalues cause no difficulty.\qed
\end{proof}

\subsection{The choice of position}

We extend the normalization in~\cite[Lemma A.2]{KOW} to a larger class of functions.

\begin{lemma}\label{tr:norm}
Suppose $g$ is continuous on the positive half-line and there are constants $p,q,r>0$ with
\[
       p\log t-r\le g(t)\le p\log t+r+qt\qquad(t>0).
\]
Some invertible linear image of $\nu$ has $\E g(\tau)=0$ for its Gaussian transport.
\end{lemma}
\begin{proof}
For $A\succ0$ let $\mathcal T_A,\tau_A$ correspond to $A_\#\nu$,
and put $G(A)=\E g(\tau_A)$. On $\delta I\preceq A\preceq NI$ the
spectra of $\tau_A$ lie in $[\delta/\sqrt\beta,N/\sqrt\alpha]$.
To see continuity, put $V_A(y)=V(A^{-1}y)+\log\det A$.
For $A,B$ in this interval, strong concavity of $\log\det$ gives
\begin{align*}
 \frac{\alpha}{2N^2}\E\|\tau_B-\tau_A\|_{\HS}^2
 &\le \E\tr\big(\tau_A^{-1}(\tau_B-\tau_A)\big)
           -\log\frac{\det B}{\det A}\\
 &\le \int\big(V(A^{-1}Bx)-V(x)\big)\,d\nu(x)
           -\log\frac{\det B}{\det A}.
\end{align*}
Indeed, $-D^2\log\det(X)[Y,Y]=\tr(X^{-1}YX^{-1}Y)\ge
\alpha\|Y\|_{\HS}^2/N^2$ on the spectral interval and the change of
variables gives $\E\log\det\tau_B-\E\log\det\tau_A=\log(\det B/\det A)$.
For the second line apply~\eqref{tr:parts} to $\mathcal T_A$ with
$W=\mathcal T_B-\mathcal T_A$ and use convexity of $V_A$.
As $B\to A$ the bound tends to zero by quadratic growth of $V$.
Uniform continuity and boundedness of the functional calculus on this
compact spectral range now give continuity of $G$.

Let $m_2^2=\int\|x\|^2\,d\nu(x)$. For a unit eigenvector $u$ of $A$
with eigenvalue $a$, Gaussian integration by parts and~\eqref{tr:parts}
with $W(x)=\ip{x}{u}u$, respectively, give for $Z\sim\gamma$
\begin{align*}
 \E u^{\mathsf T}\tau_Au
 &=\E\ip{Z}{u}\ip{\mathcal T_A(Z)}{u}\le a m_2,\\
 \E u^{\mathsf T}\tau_A^{-1}u
 &=a^{-1}\E\big[\ip{Z}{u}\,\partial_u V(A^{-1}\mathcal T_A(Z))\big]
 \le\beta m_2/a,
\end{align*}
since $\|\nabla V(x)\|\le\beta\|x\|$. Jensen's inequality for $\log$
in direction $u$, applied to $\tau_A$ and $\tau_A^{-1}$, yields
\[
  p\log(a/(\beta m_2))-r\ \le\ u^{\mathsf T}G(A)u\ \le\
  p\log(a m_2)+r+qa m_2 .
\]
Choose $N$ large and $\delta$ small so these bounds force a positive
sign at $a=N$ and a negative one at $a=\delta$.

Take a Brouwer fixed point of the map projecting $A-G(A)$ in Hilbert--Schmidt distance onto the compact convex matrix interval. At a fixed point $\tr(G(A)(B-A))\ge0$ for all $B$ in this interval. Choosing $B-A$ a small inward multiple of $uu^{\mathsf T}$ excludes both boundary cases. Thus the fixed point is interior and $G(A)=0$.\qed
\end{proof}

\subsection{Keeping the directional means}

For $\ell>0$ put $g(t)=h(t)+\ell(t-1)$. The following inequality is proved in Section~\ref{tr:cert}.

\begin{lemma}\label{tr:scalar}
There exist $\ell>0$ and $h$ satisfying Lemma~\ref{tr:test}, logarithmic with positive coefficient near zero and affine with positive slope near infinity, such that for each $m>0$ one can choose $a,d\in\R$ and $p>0$ for which, for every $t>0$,
\begin{align}
 F_m(t)={}&c+\log t-\theta(t)+2h(t)^2-2\ell^2(m-1)^2\nonumber\\
          &+a(t-m)+d g(t)-\frac p2\left(\frac23m^2+\frac13t^2\right)
          +\tfrac12\log p>0.\label{tr:eq:F}
\end{align}
Moreover $g$ is strictly increasing and concave, and
$g(e^{-1/10})<0$, $\theta(e^{-1/10})>\eta$.
\end{lemma}

\begin{proof}[of Theorem~\ref{tr:main} assuming Lemma~\ref{tr:scalar}]
Start with a smooth law $\nu$ as above with $\nabla^2V\succeq 2tI$
and covariance $D$. Apply Lemma~\ref{tr:norm} to $g$, whose growth
bounds follow from the two tails. Write $\mathcal T,\tau,P$ for
the transport quantities of the resulting law $A_\#\nu$. Then
$\E g(\tau)=0$, so $\E h(\tau)=\ell(I-U)$ for $U=\E\tau$.
For each unit vector $e$ use the positive linear functional
\[
 \omega_e[k]=\E\ip{k(\tau)e}{e},\qquad \omega_e[1]=1.
\]
Take an orthonormal eigenbasis $e_i$ of $U$, with eigenvalues $m_i$.
Write $\omega_i=\omega_{e_i}$ and let $D'=ADA^{\mathsf T}$ in this basis.
Apply the odd case of~\eqref{tr:parity} to $\ip{\mathcal T}{e_i}$,
whose mean gradient is $m_i e_i$.
Writing $s$ for the scalar argument gives
\[
 D'_{ii}\le m_i^2+\tfrac13(\omega_i[s^2]-m_i^2).
\]
Apply $\omega_i$ to~\eqref{tr:eq:F} at $m=m_i$ with the corresponding
$a_i,d_i,p_i$. The terms with $a_i,d_i$ vanish since
$\omega_i[s]=m_i$ and $\omega_i[g]=0$.
Summing, the two squared terms and $-\theta$ contribute
\[
 2\E\|h(\tau)-\E h(\tau)\|_{\HS}^2-\E\tr\theta(\tau)
 \le -\E\tr(\theta(\tau)P)
\]
by Lemma~\ref{tr:test}. Consequently
\begin{align*}
 cn+\E\log\det\tau-\E\tr(\theta(\tau)P)
 &\ge\tfrac12\sum_i(p_i D'_{ii}-\log p_i)\\
 &\ge\tfrac12(n+\log\det D')
\end{align*}
by $u-\log u\ge1$ and Hadamard's inequality. Now
$\mathcal H(A_\#\nu)=\tfrac n2\log(2\pi e)+\E\log\det\tau$, and both
entropy and half the log covariance determinant change by $\log|\det A|$.

To bound the gain, fix $e$ and set $m=\omega_e[s]$, $a=\omega_e[s^2]$.
Concavity gives $g(m)\ge\omega_e[g]=0$, so $a/m\ge m\ge e^{-1/10}$.
For the convex $F(s)=s\theta(s)$ of Lemma~\ref{tr:test}, Jensen's
inequality with weights $s/m$ gives
\[
 \omega_e[s^2\theta(s)]=\omega_e[sF(s)]\ge mF(a/m)
       =a\theta(a/m)\ge\eta a,
\]
since $\theta$ is nondecreasing. The odd bound in~\eqref{tr:parity}
applied to linear functionals of $\mathcal T$ gives $\E\tau^2\succeq ADA^{\mathsf T}$.
The potential $V_A(y)=V(A^{-1}y)+\log|\det A|$ satisfies $\nabla^2 V_A\succeq 2t A^{-\mathsf T}A^{-1}$, hence
\[
 \E\tr(\theta(\tau)P)
 \ge 2t\tr\big(A^{-\mathsf T}A^{-1}\E(\tau^2\theta(\tau))\big)
 \ge 2t\eta\tr D .
\]
This proves~\eqref{tilt:entropy} for the smooth law $\nu$ with covariance $D$.

For $K=-K$ take a dense sequence of unit vectors $u_i$ starting with
the coordinate vectors, and put $a_i=\max_{x\in K}\ip{x}{u_i}$.
Approximate $\nu_C$ by normalizing the densities
\[
 f_j(x)=e^{-x^{\mathsf T}Cx-\|x\|^2/(2j)}
   \prod_{i=1}^{j}\prod_{\pm}
   \big(1+\exp(j(\pm\ip{x}{u_i}-a_i))\big)^{-1}.
\]
The Hessian of $-\log f_j$ lies between $2C+I/j$ and
$2C+(1/j+j^3/2)I$, since $(\log(1+e^s))''\in[0,1/4]$.
In the interior the support inequalities have a common positive slack,
so the product tends to one. Outside $K$ separation and density give
a violated inequality and the product tends to zero. The boundary is
null. For $j\ge n$ the coordinate factors give
$f_j(x)\le\exp(\sum_{i\le n}a_i-\sum_{i\le n}|x_i|)$.
Thus dominated convergence applies to mass, second moments and entropy
using $|f_j\log f_j|\le 2\sqrt{f_j}$. This proves~\eqref{tilt:entropy}.
At $C=0$ the entropy is $\log\vol K$, giving $12L_K^2\le B$.

For the lattice conclusion, maximize $M$ in each rank using
Lemma~\ref{lem:compact}, as in~\cite[Theorem~6.7]{RSD}. A proper
nonzero section of covolume one gives the result by Lemma~\ref{lem:round}
and induction on the two stable factors. Otherwise the first variation
in Lemma~\ref{lem:compact} vanishes in every traceless symmetric
direction, so the cell is isotropic and $M=n L_{\Vor(L)}^2$.\qed
\end{proof}

\subsection{A rational certificate for the scalar inequality}\label{tr:cert}

Set $\ell=0.1154824$, $H(u)=h(e^u)$, $H(0)=0.0687220$. The table specifies $b=H'$ at 31 knots, obtained by dividing the intervals $[-8,-4]$, $[-4,-2]$, $[-2,-1]$, $[-1,0]$ and $[0,9/20]$ into $5,5,5,10,5$ equal parts respectively, counting each shared endpoint once.

Interpolate $b$ linearly between knots. To the left use $b(u)=b(-8)$, and to the right of $u_*=9/20$ use $b(u)=b(u_*)e^{u-u_*}$. Since $th'(t)=b(\log t)$ for $t>0$, continuity of $b$ gives $h\in C^1(0,\infty)$. The knot values and the two extensions show that $th'(t)$ is positive and nondecreasing.
\[
\begin{array}{c|l}
 i & 10^7 b(u_i)\ \text{in increasing order of }i\\ \hline
0\text{--}4&1311740,1429650,1512010,1634248,1783575\\
5\text{--}9&1988688,2114203,2260159,2436705,2646162\\
10\text{--}14&2912454,3068318,3241467,3439985,3663375\\
15\text{--}19&3924751,4069430,4224070,4391313,4572042\\
20\text{--}24&4767569,4979691,5209772,5460135,5731214\\
25\text{--}29&6027352,6320779,6638921,6985472,7359994\\
30&7768442
\end{array}
\]
Write $\Theta(u)=\theta(e^u)$. Then $\Theta'=b^2-\Theta$ and $\Theta=b(-8)^2$ to the left of the first knot.

\begin{proof}[of Lemma~\ref{tr:scalar}]
First, $0\le b'\le b$ on the knot intervals and both tails, so
$g$ is increasing and concave since $h'(e^u)=e^{-u}b(u)>0$ is
nonincreasing. At $u=-1/10$ the recurrence for $\Theta$ below and
the upper bound for $e^u$ give $g(e^u)<0$ and $\Theta(u)>0.1813$,
as checked in \texttt{tilt}.
We verify $F_m(t)>v$ at the following parameter values.
\[
\begin{array}{r|rrrr}
10^7 m &10^7 a&10^7 p&10^7 d&10^7 v\\ \hline
9000000&0&12285740&-7962760&90000\\
9300000&-5531069&10953895&-1094923&11631\\
9400000&-6036340&10563228&-586029&2938\\
9500000&-6400139&10236035&-244661&65\\
9525000&-6449214&10187289&-200868&31\\
9550000&-6458551&10177179&-192912&33\\
9600000&-6479538&10153443&-175428&33\\
9650000&-6495286&10134457&-162935&33\\
9700000&-6518964&10102123&-145791&33\\
9750000&-6537102&10075442&-133566&33\\
9800000&-6550331&10054170&-125527&33\\
9850000&-6571400&10016340&-114434&31\\
9900000&-6589378&9978213&-107187&31\\
9937500&-6596769&9961103&-105014&22\\
9975000&-6631252&9881827&-94825&138\\
10050000&-6704172&9721977&-72603&1073\\
10200000&-6852120&9412176&-26218&5800\\
12000000&-8670109&6582571&654266&345807\\
16000000&-15432910&3449352&4694941&3096563
\end{array}
\]
Below $9/10$ use the first row's $a,p,d$. The dependence on $m$ is concave, with the smaller endpoint value at $9/10$ by direct comparison. Between consecutive rows interpolate $m,a,p,d$ linearly with parameter $x\in[0,1]$. Write $\Delta$ for the final minus initial value, and let subscripts 0 and 1 designate endpoints. The only nonlinear terms in $x$ are
$-2\ell^2(m-1)^2-am-pm^2/3+\tfrac12\log p$.
Differentiating twice gives the upper bound
\[
 K=-\left(4\ell^2+\tfrac23\min_i p_i\right)(\Delta m)^2
    -2\Delta a\,\Delta m-\tfrac43\min_i(m_i\Delta p)\,\Delta m
    -\frac{(\Delta p)^2}{2(\max_i p_i)^2}.
\]
Thus $F_m(t)>(1-x)v_0+xv_1-Kx(1-x)/2$. For every adjacent pair
this quadratic is positive on $[0,1]$, as checked at the endpoints
and at any interior minimum.

For $m\ge M=8/5$ take
\[
 p=7/10,\quad a=-2m/3-4\ell^2(m-1),\quad d=4\ell(m-1),\quad q=1+6\ell^2.
\]
Expanding~\eqref{tr:eq:F} gives
\begin{align*}
 F_m(t)={}&c+\log t-\theta(t)+\tfrac2q g(t)^2-\tfrac12 t^2
  +\tfrac12\log p+(1-p)\left(\tfrac13m^2+\tfrac16t^2\right)\\
  &+\tfrac q3\big(t-m-6\ell g(t)/q\big)^2.
\end{align*}
Discard the last square and replace $m^2$ by $M^2$. The resulting univariate inequality is checked alongside the table rows.

\paragraph{Verification by first derivatives.}
Write $u=\log t$ and $\Theta(u)=\theta(e^u)$ as above. For each of
the 19 rows and the last inequality we must check
\[
 G(u)=D+u-\Theta(u)+P(H(u),e^u,1)>0,
\]
where $P$ is a homogeneous quadratic. For a table row, subtract $v$
and take
\begin{align*}
 D&=c-2\ell^2(m-1)^2-am-d\ell-pm^2/3+\tfrac12\log p-v,\\
 P(X,Y,Z)&=2X^2+dXZ+(a+d\ell)YZ-pY^2/6.
\end{align*}
For the last inequality take
\[
 D=c+(1-p)M^2/3+\tfrac12\log p,\qquad
 P(X,Y,Z)=2(X+\ell(Y-Z))^2/q-(2+p)Y^2/6 .
\]
The only derivative needed is
\[
 G'=1+\Theta+R(H,e^u,1,b),\quad
 R(X,Y,Z,w)=-w^2+wP_X(X,Y,Z)+Y P_Y(X,Y,Z).
\]

Both tails follow from this formula. For $u\le-10$, $R$ increases
with $X$ at $w=b(-8)$, so set $H=H(-10)$ and use
$0\le e^u\le e^{-10}$ to obtain $G'<0$.
For $u\ge2$ set $z=e^{u_*-u}\in[0,1/4]$ and $b_*=b(u_*)$.
By homogeneity, dropping $z^2(1+\Theta)$ gives
\[
 z^2G'\ge R\big(b_*+(H(u_*)-b_*)z,e^{u_*},z,b_*\big)>0.
\]
Both signs hold by interval substitution in all 20 tests.

For the compact interval $[-10,2]$, start with the knots and both
endpoints. On each linear piece of $b$ of slope $r$, $H$ is obtained
by exact integration and
\[
 \Theta(u_i+s)=V(b(u_i+s))+
       (\Theta(u_i)-V(b(u_i)))e^{-s},\qquad V(x)=(x-r)^2+r^2 .
\]
For $u\ge u_*$ use
$H(u)=H(u_*)+b(u)-b_*$ and
$\Theta(u)=b(u)^2/3+(\Theta(u_*)-b_*^2/3)e^{u_*-u}$.
Since $\Theta$ averages $b^2$ over earlier arguments,
$\Theta'=b^2-\Theta\ge0$. Thus $H,\Theta,b,e^u$ are nondecreasing,
and we use their endpoint bounds to enclose $G'$ on $[x,y]$.
Verify positivity of $G$ at both ends. This suffices if $G'$ has
fixed sign. Otherwise compare with the nearer endpoint, which suffices
if
\[
  2\min\{G(x),G(y)\}>(y-x)\sup_{[x,y]}|G'|.
\]
If neither test succeeds, bisect. This gives $11\,842$ accepted intervals in total and at most
13 bisection levels.

The program \texttt{transport} uses rational arithmetic with interval
operations rounded outwards on a grid of spacing $10^{-30}$.
For $e^x$, divide $x$ by 16, use the degree-25 Taylor polynomial on
$[-1,1]$ with error at most $3/26!$, then square four times.
For $\log p$ use the odd series for $2\operatorname{arctanh} z$
through degree 99, where $z=(p-1)/(p+1)$, with error at most
$2|z|^{101}/(101(1-z^2))$. For the bound on $B$, use 70 and 71 terms of each
alternating series in $\pi/4=\arctan(1/2)+\arctan(1/3)$ for lower and upper
bounds on $\pi$, respectively. This gives $B<1.02386798$.\qed
\end{proof}
\endgroup

\section{Moment bounds from a quadratic tilt}\label{tilt:sec}

\begingroup
\begin{theorem}\label{tilt:main}
Let $B_0$ denote the constant $B$ of Theorem~\ref{tr:main} and put
$d=0.16$. For every stable lattice of rank $n$,
\[
 12M\le
 \begin{cases}
 n & (n\le57),\\
 B_0n-d\sqrt n & (n\ge58).
 \end{cases}
\]
In the first case equality holds only for orthogonal images of $\Z^n$.
\end{theorem}

We obtain both bounds by applying~\eqref{tilt:entropy} to the same
quadratic tilt of an isotropic Voronoi cell. Optimizing over positive
semidefinite corrections ensures that no covariance eigenvalue
increases. In low ranks we keep track of the integer number of
eigenvalues that can reach the largest allowed loss.

\subsection{Induction and the dual minimum}

Consider a first failure, including a noncubic equality in the first
case. Choose a stable maximizer $L$ of $M$ by Lemma~\ref{lem:compact},
taking a noncubic one if there is a tie. Then $n\ge2$.
Write $A_h=1$ for $h\le57$ and $A_h=B_0-d/\sqrt h$ otherwise.
This sequence is nondecreasing. By induction $12M(J)\le A_h\rk J$
for stable $J$ of rank less than $n$ and at most $h$.
A primitive proper nonzero section of covolume one would give
$12M(L)\le A_n n$ by Lemma~\ref{lem:round}. If $n\le57$ and equality
holds, both factors are cubic by induction and their sum is orthogonal,
also impossible. Thus $L$ is strictly stable. For $X$ uniform on its
Voronoi cell $K$, Lemma~\ref{lem:compact} gives $\Cov(X)=\sigma^2 I$ and
\[
  1\le A_n\le 12\sigma^2=12M/n\le B_0,
\]
with strict middle inequality for $n\ge58$.

Let $s=\lambda_1(L^*)^2>1$. Filter the section perpendicular to
a shortest dual vector as in~\eqref{eq:filt}. By the layer inequality
and induction, with $h=n-1$,
\begin{equation}\label{tilt:split}
  (n+1)A_n\le(n+1)12\sigma^2
       \le A_h(h+U)+2/s .
\end{equation}
For $n\le57$ this requires $U-2+2/s\ge0$, excluding $1<s<2$
by $U\le s-1$. For $n\ge58$ we may bound $A_h$ above by $B_0-d/\sqrt h$
even at $h=57$. Since $\sqrt n-\sqrt h+1/\sqrt n\le 3/(2\sqrt h)$,
we obtain the necessary condition
\begin{equation}\label{tilt:finer}
 (B_0-a)U-2B_0+2/s+3a/2>0,
 \qquad a=d/\sqrt h\in[0,2d/15].
\end{equation}

On each of the following intervals, $U\le j(s^{1/j}-1)$.
\[
\begin{array}{c|cccc}
 [l,r]&[1,2]&[2,3.68]&[3.68,4.45]&[4.45,\infty)\\
 j&1&6&20&26
\end{array}
\]
Indeed if the last block has rank $k\ge j$, its squared scale is at
most $s^{1/j}$ by the product constraint. Otherwise~\eqref{eq:last}
with $m_0=s$ and $G_{k+1}^{k+1}<l^{k(1+1/j)}$ give the same conclusion.
Thus every $t_i\le s^{1/j}$. Sum the increasing ratio
$(t_i-1)/\log t_i$, extended by $1$ at $t_i=1$, against $h_i\log t_i$, whose sum is $\log s$.

These bounds imply $s>4.55$ for $n\le57$ and $s>4.625$ for $n\ge58$.
Indeed, after substitution, both necessary conditions have left sides
convex in $\log s$. The first is strictly negative at the endpoints
of each interval from $2$ to $4.55$. The second is strictly negative
at the endpoints from $1$ to $4.625$, testing the two extremes of $a$
and $B_0\in[1.0238,1.02387]$ by separate affinity.
The script \texttt{tilt} moves the power $s^{1/j}$ to one side and
raises to the $j$th power. It uses $\pi>3.14159$ for $G_{k+1}$ and
also checks $G_n<4.55$ for $2\le n\le27$, so $n\ge28$.
In particular, through rank $27$ the layer inequality and Blichfeldt's
bound alone complete the induction on $12M\le n$ including equality.
The upper bound $B_0$ on $12\sigma^2$ is only needed from here on
in the low-rank argument.

In the low ranks the bound $26(s^{1/26}-1)+2/s$ is below $2$
at $s=4.55$ and has derivative at most one for $s\ge4.55$.
Hence~\eqref{tilt:split} gives
$12\sigma^2\le 1+(s-4.55)/(n+1)\le s/4.55$.
Together with $12\sigma^2\le B_0$ in the higher ranks, this proves
\[
   \frac{\sigma^2}{\pi^2 s}\le W,\qquad
   W=0.00187.
\]

\subsection{Optimizing the quadratic tilt}

Put $Y=\|X\|^2$ and $Z(C)=\E\exp(-X^{\mathsf T}CX)$ for $C\succeq0$.
The tilted law $\nu_C$ has density $\exp(-x^{\mathsf T}Cx)/Z(C)$
relative to the uniform law on $K$. For $q\ge0$ define
\[
 J(C)=\log Z(C)+\sigma^2\tr C,\qquad
 j(q)=\min_{C\succeq(q/\sqrt n)I} J(C).
\]
Jensen gives $J\ge0$ and $j(0)=0$. A minimizer exists since $K$ contains
a ball about zero, so integrating on a concentric ball of radius proportional
to $(1+\tr C)^{-1/2}$ gives $\log Z(C)\ge -O_K(1)-(n/2)\log(1+\tr C)$.
Moreover $J$ is convex, with gradient $\sigma^2 I-D_C$ by symmetry.
Fix any minimizer $C$ for $q$ and put $t=q/\sqrt n$. The one-sided
variations adding positive semidefinite matrices and subtracting $C-tI$
give
\[
 B:=\sigma^2 I-D_C\succeq0,\qquad \tr B(C-tI)=0 .
\]
Thus $L_q=\tr B/\sqrt n$ is nonnegative, and the supporting hyperplane
of $J$ at $C$ gives for every $p\ge0$
\begin{equation}\label{tilt:support}
 j(p)\ge j(q)+(p-q)L_q,\qquad
 H_q:=-\mathcal H(\nu_C)=qL_q-j(q)\ge0 .
\end{equation}
Indeed, every feasible matrix for $p$ has pairing with $B$ at least
$pL_q$. The entropy identity follows by integrating the log density,
and, since $K$ has volume one, $H_q$ is the relative entropy with respect to the uniform law on $K$.

An upper bound on $j$ follows by testing the scalar tilt $tI$.
In the variance inequality of \eqref{sm:cost}, take $g(y)=-e^{-ty}$ for $y\ge0$.
By the choice of $W$, $V_0=M/(\pi^2s)\le nW$ and
\[
 \operatorname{Var}(e^{-tY})
 \le \frac{t^2}{\pi^2s}\E[Y e^{-2tY}]
 \le t^2 V_0 Z(2tI).
\]
The last step uses that the exponential decreases in $Y$. It follows that
$\log Z(tI)\le2\log Z(tI/2)-\log(1-t^2V_0/4)$ when $t^2V_0<1$.
For $0\le q\le16$ put $x=Wq^2<1$. Iterating and using
$2^k\log Z(tI/2^k)\to -tM$ gives
\begin{equation}\label{tilt:cap}
 j(q)\le J(tI)\le\sum_{k\ge1}2^{k-1}\big(-\log(1-x/4^k)\big)
 \le F(q):=\frac{x}{2}+\frac{x^2}{28(1-x/4)} .
\end{equation}
Indeed $-\log(1-y)\le y+y^2/(2(1-y))$ for $0\le y<1$.
Use $1-y\ge1-x/4$ in the quadratic term and sum both geometric series.

\subsection{Controlling the covariance eigenvalues}

We need a one-dimensional estimate. For every unit vector $e$ and $r>0$,
\begin{equation}\label{tilt:laplace}
 \E\exp(-r\langle e,X\rangle^2/\sigma^2)
 \le Z_r:=\int_0^\infty \exp(-u-ru^2/2)\,du .
\end{equation}
Indeed the density $f$ of $\sqrt2|\langle e,X\rangle|/\sigma$ is
log-concave on the positive half-line by symmetry and Pr\'ekopa's theorem~\cite[Theorem~3.3]{SaW}.
It has the same mass and second moment as $e^{-u}$. The claim is immediate for identical densities. Otherwise, since the set where
$f(u)>e^{-u}$ is an interval, the difference has signs $-,+,-$ in that
order. A single sign change is impossible, as integration against
$u^2-b^2$ at the change point $b$ would contradict the two moment
identities. At the two change points draw the secant of $e^{-rv/2}$
in the variable $v=u^2$. The graph lies below this affine function
between the change points and above it outside. Integrating their
difference against $f(u)-e^{-u}$ gives \eqref{tilt:laplace}.

Let $\sigma^2(1-\delta_i)$ be the eigenvalues of $D_C$, so
$0\le\delta_i<1$. Apply \eqref{tilt:laplace} in each corresponding
eigendirection. Nonnegativity of the relative entropy of $\nu_C$ with
respect to the uniform law reweighted by
$\exp(-r\langle e,X\rangle^2/\sigma^2)$ and normalized gives
\begin{equation}\label{tilt:delta}
               \delta_i\le 1+(H_q+\log Z_r)/r .
\end{equation}

Put $D=0.02359>\log B_0$ by the cubic Taylor lower bound on $e^D$,
$u=1/\sqrt n$, $\psi(x)=-\log(1-x)$, and $d_n=nD$ for $n\le57$, $d_n=d\sqrt n$ otherwise. Apply~\eqref{tilt:entropy}
with $t=qu>0$, using $\tr D_C=n\sigma^2-L_q\sqrt n$ and
$H_q\ge(qL_q-F(q))_+$ from~\eqref{tilt:support} and~\eqref{tilt:cap}.
With $C_q(x)=2(qx-F(q))_+-4\eta qx$ this gives
\begin{equation}\label{tilt:det}
 -d_n<n\log(12\sigma^2/B_0)
 \le \sum_i\psi(\delta_i)-4\eta q\sigma^2\sqrt n-C_q(L_q).
\end{equation}
The strict lower bound follows from $12\sigma^2\ge1$ in the first range
and $12\sigma^2>B_0-d/\sqrt n>1$ in the second, integrating $1/x\le1$
above one.

\subsection{The finite contradiction}

Given $b\le j(q)$ at $0<q\le16$, suppose $L_q\le v$ for a trial
slope $v>0$. By~\eqref{tilt:support}, $H_q\le h=(qv-b)_+$.
Therefore~\eqref{tilt:delta} gives $\delta_i\le z$ for every $i$,
where $0<z<1$ is an upper bound on
\[
 \min_{1\le m\le11}\left(1+\frac{h+\log Z_r}{r}\right),\qquad r=m/8.
\]
Write $R(z)=\psi(z)/z$. If $\sigma^2\ge a>0$ then
$\sum_i\delta_i=L_q\sqrt n/\sigma^2\le T=L_q\sqrt n/a$.
We use two bounds for the sum in~\eqref{tilt:det},
\[
 \sum_i\psi(\delta_i)\le P_z(T):=
 m\psi(z)+\psi(T-mz)\le R(z)T,\qquad m=\lfloor T/z\rfloor.
\]
For a fixed sum, shifting mass between two entries in $(0,z)$
towards the larger one until an endpoint is reached can only increase
the sum of $\psi$, by convexity. This gives the first bound since
$P_z$ is increasing. The second follows from the secant on $[0,z]$.
Both functions of $T$ are continuous with slopes at least one.
Thus either upper bound with $T=L_q\sqrt n/a$, minus $C_q(L_q)$,
increases in $L_q$ since $\sqrt n/a>2q$ for the choices below.

\paragraph{Ranks at least $58$.}
Take $a=a(u)=(1.0238-du)/12$. Using $R(z)T$ in~\eqref{tilt:det},
replacing $L_q$ by $v$ and dividing by $\sqrt n$ gives
\[
          v R(z)/a(u)-4\eta a(u)q+d-u C_q(v)>0 .
\]
The left side is convex in $u$, so strict negativity at both $0$
and $2/15$ proves $L_q>v$.

\paragraph{Ranks $28$ through $57$.}
Take $a=1/12$ and use $P_z(T)$ in~\eqref{tilt:det}. In this case
$L_q>v$ follows by checking for each of the $30$ ranks that
\[
 P_z(12v\sqrt n)+nD<\eta q\sqrt n/3+C_q(v).
\]

\paragraph{Verification.}
Both ranges now use the same slopes. Start with $b=0\le j(3)$.
For $q=i/7$, $i=21,\ldots,111$, use the next integer below, read
by rows and divided by $10^6$, as $v$. Once the tests prove $L_q>v$,
replace $b$ with $b+v/7\le j(q+1/7)$ by~\eqref{tilt:support}.
\[
\begin{array}{rrrrrrr}
256&921&1544&2129&2677&3191&3801\\
4416&5007&5577&6125&6654&7163&7687\\
8189&8671&9132&9575&9999&10405&10795\\
11169&11537&11996&12473&12973&13457&13927\\
14383&14825&15255&15672&16078&16506&16921\\
17323&17713&18092&18459&18816&19164&19516\\
19858&20188&20509&20819&21120&21412&21695\\
21976&22247&22508&22761&23006&23242&23470\\
23691&23905&24112&24311&24580&24892&25198\\
25507&25807&26103&26421&26700&26967&27269\\
27539&27845&28098&28372&28626&28896&29160\\
29420&29666&29896&30122&30346&30567&30784\\
30997&31207&31414&31617&31816&32013&32206
\end{array}
\]
For rational evaluation put $I_m=\int_0^\infty u^m e^{-u-ru^2/2}\,du$.
Integration by parts gives $I_0+rI_1=1$ and
$mI_{m-1}=I_m+rI_{m+1}$ for $m\ge1$. Starting from $y_{25}=0$,
compute $y_m=mr/(1+y_{m+1})$ for $m=24,\ldots,1$.
For the true ratios $rI_m/I_{m-1}$ the terminal value is positive. The recurrence is decreasing at each step, so the even number of steps
bounds $rI_1/I_0$ from below. Thus $Z_r=I_0\le x=1/(1+y_1)$.
In the minimum defining the bound $z$, replace $\log Z_r$ by
$2\sum_{k=1,3,\ldots,9} ((x-1)/(x+1))^k/k$, an upper bound since
$x<1$. Bound $\psi(x)$ from above at every argument by
$\sum_{k=1}^{40}x^k/k+x^{41}/(41(1-x))$. Round $z$
upwards and $\sqrt n$ outwards to multiples of $10^{-10}$. All
tests pass in \texttt{tilt}. In both ranges we obtain the same
contradiction to~\eqref{tilt:cap},
\[
 j(16)\ge\frac{34\,821}{140\,000}>
 \frac{2\,992\,748}{12\,035\,625}=F(16).\qquad\square
\]
\endgroup

\section{A moment bound with a positive threshold}\label{mt:sec}

We prove Proposition~\ref{prop:mom}. The claim is that $E=12M-n>0$
forces $n-R>19.5+E/0.03$. We strengthen this to an inductive bound
in terms of a convex function of the deficit. Its slope increases
gradually from zero. The change in the bound on passing to a section
will compensate for the excess in the squared scales of its blocks.

\subsection{The induction function}

Set $K=19.5$, $D=120$, $\ell=0.018$, $\lambda=0.030$ and $\nu=1.01$,
all local to this section. Put
\begin{align*}
 \Phi(k)&=Kk+Dk^2/2+47(k-\ell)_+^2/(\lambda-k)
      &&(0\le k<\lambda),\\
 \Phi_n(k)&=\Phi(k)/(1-\nu\Phi(k)/n)
      &&(\nu\Phi(k)<n).
\end{align*}
Write $S_n$ for the minimum of Section~\ref{px:saddle} with parameters
\[
 p=6.9,\qquad b=b_n=4.60(1-0.525/\sqrt n)\qquad(n\ge58).
\]
Thus $b_*=4.28\le b<4.60$. Below rank $58$ use $S_n=R$.
We prove the stronger bound
\begin{equation}\label{mt:target}
 E\le f_n(n-S_n),\qquad f_n(t)=
 \max_{\substack{0\le k<\lambda\\ \nu\Phi(k)<n}}
       \{kt-\Phi_n(k)\}.
\end{equation}

The program \texttt{induction} checks all finite comparisons below
using rational arithmetic. To bound $a^{1/h}$ from above, it uses integer
powers to find the least multiple of $10^{-9}$ strictly above the root. For $G_i^i$, where
$G_i=(2/\pi)\Gamma_{\rm E}(2+i/2)^{2/i}$ for $i\ge2$ is Blichfeldt's
bound, it cancels any factor of $\pi$ in the squared gamma value before
using $\pi>3.14159$.

The function $f_n$ is nonnegative, convex and nondecreasing, with
$f_n(0)=0$. Thus on nonnegative arguments it is superadditive and
$t f_n(y)\le f_n(ty)$ for $t\ge1$. The derivative $\Phi_n'(k)=\Phi'(k)/(1-\nu\Phi(k)/n)^2$
starts at $K$, tends to infinity at the right boundary, and increases
at rate at least $D$. Indeed the derivative of the last term of $\Phi$
is
\[
 \big(0.006768/(\lambda-k)^2-47\big)_+ .
\]
Thus $f'_n(t)$ equals the unique maximizing $k$. It vanishes up to $K$
and thereafter solves $\Phi_n'(k)=t$. As the rank increases, both
$\Phi_n$ and $\Phi_n'$ decrease at each fixed $k>0$ in their domain.
Thus $f_n$ and $f'_n$ are nondecreasing with the rank.

One square completion controls changes in both rank and argument.
For $1\le m\le n$, $k=f'_n(\tau)$ and $a=\Phi_n(k)/n$, we have
\begin{equation}\label{mt:drop}
 f_m(\tau+z)-f_n(\tau)
 \le kz+z^2/(2D)-\nu(n-m)a^2\qquad(z\in\R).
\end{equation}
Indeed, for every $v$ admissible in rank $m$,
\[
 \Phi_m(v)=\max_{u\ge0}\big\{(1+\nu u)^2\Phi(v)-\nu m u^2\big\},
\]
with optimizer $u=\Phi_m(v)/m$. Take $u=a$. In rank $n$ this
quadratic expression in $u$ attains $\Phi_n(k)$ at $v=k$, and
its derivative in $v$ there is $\Phi_n'(k)$, equal to $\tau$
if $k>0$ and at least $\tau$ otherwise. Since $\Phi(v)-Dv^2/2$
is convex, we obtain
\[
 \Phi_m(v)\ge\Phi_n(k)+\tau(v-k)+D(v-k)^2/2+\nu(n-m)a^2.
\]
Subtract this from $v(\tau+z)$ and use
$(v-k)z-D(v-k)^2/2\le z^2/(2D)$.

\subsection{Projection at a first failure}

Write $\tau=n-S_n$ for the deficit in~\eqref{mt:target} within this section.
If~\eqref{mt:target} fails, maximize
$V=E-f_n(\tau)>0$ in the least failing rank $n$. By
Theorem~\ref{tilt:main}, $n\ge58$. Compactness and continuity give
a maximum. A proper primitive section of covolume one would give two
stable factors. On factors of rank $h\ge58$ use their optimizers for
$S_h$ and on smaller factors use $I$, assigning deficit zero to the latter.
The direct sum is feasible, and its cost on each factor cannot increase
under the ambient parameters since $b_n\ge b_h$ for the larger factors.
Hence $\tau$ dominates the sum of the assigned deficits. By successive
rounding, induction and superadditivity this gives $V\le0$. Thus the
maximum is interior.

\paragraph{Bounds from the tilted moment estimate.}
Put $x=\tau/n$, $X=0.796$ and $\rho=0.02387$.
By Theorem~\ref{tilt:main}, for every admissible $v>0$,
\begin{equation}\label{mt:x}
 x<\frac{\rho-0.16/\sqrt n+\Phi_n(v)/n}{v}.
\end{equation}
For $58\le n\le125$ take $v=0.022$ to get $x<0.64$.
For $125\le n\le400$ take $v=0.025$ to get $x<0.75$.
For fixed $v$ the right side is convex in $1/\sqrt n$, so we only
check endpoints, rounding $1/\sqrt n$ down on the $10^{-6}$ grid
in the negative term.

For $n\ge400$ take $v=\lambda-0.1/\sqrt n>\ell$. Expanding
the last term of $\Phi$ gives
\[
 \Phi(v)\le K\lambda+D\lambda^2/2+0.068\sqrt n-1.128+
                  47\cdot0.1/\sqrt n<0.068\sqrt n-0.25.
\]
Here $\Phi_n(v)-\Phi(v)=\nu\Phi(v)^2/(n-\nu\Phi(v))<0.01$.
Since $\lambda X>\rho$ and $0.16-0.1X-0.068>0.4\lambda$,
we get $nv(X-x)>0.4\lambda\sqrt n+0.24$ and hence
\begin{equation}\label{mt:reserve}
 x<X,\qquad n(X-x)>0.4\sqrt n+8\quad(n\ge400).
\end{equation}
In particular $x<X$ at every failing rank, and $x\ge0.75$ forces
$n>400$.

\paragraph{The maximizing slope.}
Put $k=f'_n(\tau)$ and $Y=\Phi_n(k)/(kn)$, taking $Y=0$ if $k=0$.
We claim that
\begin{equation}\label{mt:slope}
 kY\le0.083/\sqrt n,\qquad Y<c=0.44 .
\end{equation}
In fact $\Phi_n(v)\le0.083\sqrt n$ whenever $\Phi'(v)\le n$.
This covers $v=k$ since either $k=0$ or $\Phi'(k)\le\Phi_n'(k)=\tau<n$. For $v>\ell$ put $z=\lambda-v<0.012$.
Then $K+Dv>21$ and
\[
 \Phi(v)=0.006768/z-0.489+23.9z+60z^2
  \le \sqrt{0.006768(n+26)}-0.19
  < 0.083\sqrt n-\nu\cdot0.083^2 .
\]
For the last step use $\sqrt{n+26}\le\sqrt n+13/\sqrt n$.
For $v\le\ell$ the same upper bound follows from
$\Phi(v)\le\Phi(\ell)$. Division by $1-\nu\Phi(v)/n$ proves
the claim about $\Phi_n$. Finally for $58\le n\le80$ and
$80\le n\le120$ take $v=0.022,0.024$, respectively.
In each case $\Phi'(v)>Xn$ gives $k<v$, so
$Y\le\Phi_n(v)/(nv)<c$ by convexity and substitution at the lower
rank endpoint. For $n\ge120$ use $Y\le0.083/(\ell\sqrt n)$ when
$k\ge\ell$ and $Y\le\Phi_{58}(\ell)/(58\ell)$ otherwise.

\paragraph{The shortest frame vector.}
Apply Lemma~\ref{px:variation} with $f=f_n$. From $V>0$ and
\eqref{px:stat} we get $\xi\ge1+k(1-Y)$ since $k$ attains the
maximum in~\eqref{mt:target}.
Choose a shortest vector $w$ in the frame and put
\[
 s=\|w\|^2,\quad r=1/s,\quad d=1-r,\quad u=w/\sqrt s,\quad
 z=C[u],\quad q=Q[u].
\]
Tracing the frame and using~\eqref{px:mass} gives
$s(S_n+b\tr Q)\le n+\tr Q$. In particular
\begin{equation}\label{mt:q}
 0<d\le x,\qquad s<5,\qquad (b-r)\tr Q\le n(x-d),
\end{equation}
where strict stability gives $s>1$. Uniformity modulo one gives $z\ge r$.
We also have
\begin{equation}\label{mt:z}
 z-r\ge(g-\alpha)_+,\quad
 g=(1+k)d-kY,\quad
 \alpha=\min(kpr,\sigma q),\quad \sigma=0.138 .
\end{equation}
Indeed $T[u]=r$, so $k(TQ)[u]\le kpr$. On eigenspaces of $T$ above
$b$, $Q=pI$ and $kTP\preceq\xi I$. Together with the eigenspaces at or
below $b$ this yields $kTQ\preceq\max(kb,\xi/(1+p))Q$. As
$\xi-\max(kb,\xi/(1+p))q$ is nondecreasing in $\xi$, we may first
replace $\xi$ by its lower bound and then use
$\sigma\ge\max(4.60\lambda,(1+\lambda)/(1+p))$.

\paragraph{Allowing a shorter vector.}
We also use $s,r,d,u,z,q$ for a primitive dual vector strictly shorter
than the shortest frame vector. For it $z\ge r$ still holds, while
\eqref{mt:z} is used only for the frame vector.
In both cases filter $\Gamma=L\cap u^\perp$ into factors $\sqrt{t_i}J_i$
with $J_i$ stable of rank $h_i$. We have
\[
 1\le t_1\le\cdots\le t_l,\qquad \prod_i t_i^{h_i}=s,\qquad
 \log s\le U:=\sum_i h_i(t_i-1)\le s-1 .
\]
Call a block positive if $E_i:=12M(J_i)-h_i>0$.
By Theorem~\ref{tilt:main} each positive block has rank at least $58$.
We use two rules for choosing a prefix. Retain the whole section or stop at the
last positive block, taking that prefix to be empty if there is none.
Write $j$ for the rank of the discarded suffix and $U=U_0+U_1$ for
the sums over the retained and discarded blocks. The suffix contains
no positive block. When applying the first rule we require $s\le1/(1-0.64)$
for a frame vector, or $s\le2.22$ for a shorter vector. Thus every
retained scale lies below $b$. Indeed for the prefix choice the largest
retained scale occurs at least $58$ times, so is at most $s^{1/58}<1.03$.
For the shorter vector we always take the whole section, with $j=0$.

\paragraph{Rescaling a block.}
Let $\eta=1.31$ and take $e=0$ when $d\le d_*=0.26/\sqrt n$, $e=\eta$ otherwise.
For a positive block of rank $h\ge58$, write $t$ for its squared scale
and $T_h$ for an optimizer of $S_h$ on the stable factor. We claim
that a feasible form on the scaled block has ambient cost at most
\[
                  t S_h+e h(t-1).
\]
When $d\le d_*$, take $tT_h$. Indeed
\[
 h\log(b_n/b_h)\ge
 \frac{0.525\,h(1/\sqrt h-1/\sqrt n)}{1-0.525/\sqrt n}
 \ge \frac{d_*}{1-d_*}\ge\log s\ge h\log t.
\]
For the middle inequality, $\sqrt h-h/\sqrt n$ is concave in $h$
on $[1,n-1]$. At both endpoints its value is at least $0.497/\sqrt n$,
using $\sqrt{57}/(\sqrt{58}+\sqrt{57})>0.497$.
Thus $tb_h\le b_n$.
In general take
\[
 (t-a)T_h+a I,\qquad a=\frac{b(t-1)}{b-1}\le\eta(t-1).
\]
Here $0\le a\le t$ since $t<b$. The form divided by $t$ is a convex
combination of $T_h$ and $I$, which proves feasibility by scaling. Subtracting $bI$ gives $(t-a)(T_h-bI)$. The cost is thus
at most $(t-a)S_h+a h$, as claimed. For all other retained blocks use $tI$ at cost $th$.

Let $W$ be the orthogonal complement of the prefix. Apply
\eqref{px:project} to the direct sum of these forms. Its left side is
at most the ambient cost, hence at most
$n-1-j+(1+e)U_0-D_0$, where $D_0$ is the sum of
$t_i(h_i-S_{h_i}(J_i))$ over positive blocks.
The right side of~\eqref{px:project} is
$S_n+b\tr_W Q-\sum_{v\in W}a_v$. For the shortest
frame vector the last sum is at most $r(j+1+\tr_W Q)$ by tracing the
frame on $W$. For a shorter vector the sum vanishes since $W$ is then
its line and the frame uses primitive vectors. Since $\tr_W Q\ge q$
we obtain $D_0\le\tau-\delta$, where
\[
 \delta=
 \begin{cases}
 (j+1)d-(1+e)U_0+(b-r)q &\text{for the shortest frame vector},\\
 1-(1+e)U+bq &\text{for a shorter vector}.
 \end{cases}
\]
For positive blocks let $\tau_i=h_i-S_{h_i}(J_i)$. All such blocks are
retained and satisfy $\tau_i>K$ by induction. Hence
\[
 12M(\Gamma)-(n-1+U)
 \le\sum_{E_i>0}t_i E_i\le\sum_{E_i>0}t_i f_{h_i}(\tau_i)
 \le f_{n-1}(D_0)\le f_{n-1}(\tau-\delta).
\]
Here we used successive rounding, monotonicity in the rank,
$t f_{n-1}(v)\le f_{n-1}(tv)$ for $t\ge1$ and superadditivity.
The layer inequality
$12M(L)+z\le12M(\Gamma)+2r$ gives the common estimate
\begin{equation}\label{mt:master}
 V\le U-d-(z-r)+f_{n-1}(\tau-\delta)-f_n(\tau).
\end{equation}

\subsection{Short frame vectors}

For $d\le c$ take the whole section and put $\beta=(b_*-1)/\sigma$.
Write $u_0=s-1\ge U$, $v=u_0-d=d^2/(1-d)$ and $Z=v+eu_0$.
By~\eqref{mt:z}, \eqref{mt:master} and $q\ge\alpha/\sigma$,
\begin{equation}\label{mt:short}
 V\le u_0-d-(g-\alpha)_+
       +f_{n-1}(\tau+Z-\beta\alpha)-f_n(\tau).
\end{equation}
For fixed $d$ the right side is convex up to $\alpha=g$ and nonincreasing
thereafter. Thus test $\alpha=0$ and, for $g>0$, also
$\alpha=\min(g,kpr)$. Where $e$ and the affine branches are fixed,
each expression is convex in $d$ by convexity of $u_0$ and the convexity and
monotonicity of $f_{n-1}$.

The affine branches
change at
\[
 d_0=\frac{kY}{1+k},\qquad d_1=\frac{k(Y+p)}{1+(1+p)k}.
\]
Here $0\le d_0\le d_1\le\lambda(c+p)<c$ and $d_0<d_*$ by
\eqref{mt:slope}. For $\alpha=0$ the only
branch change is at $d_0$. For the other test, $\alpha=g$ between
$d_0$ and $d_1$ and $\alpha=kpr$ thereafter. We must also allow for
the jump in $e$ at $d_*$. At zero the bound is nonpositive. We check
the endpoint $c$ below for every $0\le k<\lambda$.

At $d_0$ we have $e=0$ and $\alpha=0$ in the test. The
right side of~\eqref{mt:short} is at most
\[
 (1+k)v+\frac{v^2}{2D}-\nu k^2Y^2
\]
by~\eqref{mt:drop} with $m=n-1$ and $z=v$. This is nonpositive since
$(1+k)v=k^2Y^2/(1+k-kY)\le k^2Y^2$ and
$1+\lambda^2c^2/(2D)<\nu$.

For the branch $\alpha=kpr$ on $[d_1,c]$ we use $e=\eta$
throughout, which can only increase the bound. At $d_1$ this also
bounds the branch $\alpha=g$ when it reaches $d_1$. Put
\[
 J=(c+p)^2,\quad R_0=\frac{1+(1-c)\lambda}{1+(1+p)\lambda},
 \qquad Z_0=\min\{D,\beta pR_0-\lambda J-\eta(c+p)\}.
\]
At $d=d_1$ we have $u_0=k(Y+p)/(1+(1-Y)k)\le k(c+p)$,
$v=du_0\le k^2J$ and $r\ge R_0$. Thus the argument in
\eqref{mt:short} drops by at least $kZ_0$. Direct substitution gives
$Z_0>0$ and $J< Z_0-Z_0^2/(2D)$, so~\eqref{mt:drop} suffices.

It remains to check $d=d_*$ for $\alpha=0$ and, if $d\le d_1$,
for $\alpha=g$. Use $e=\eta$ to cover both sides. By~\eqref{mt:slope}
and $d_*\le4/58$ we have
\[
 g\ge0.68d,\quad
 v\le(4/54)d,\quad Z\le a_0d,\quad a_0=4/54+\eta\cdot58/54 .
\]
For $\alpha=0$ the bound is at most $(4/54-0.68+\lambda a_0)d<0$.
For $\alpha=g$ we have $\beta g-Z\ge14.5d$ and $k\ge d/(c+p)$.
By~\eqref{mt:drop} the decrease in $f_n$ is at least
$d^2(14.5/(c+p)-14.5^2/(2D))>(58/54)d^2\ge v$.

Finally at $d=c$ we have $g\ge c\ge kpr$ since $Y<c$.
With $e=\eta$ and $\alpha=0$, the bound is at most
$u_0-2c+\lambda Z<0$. With $\alpha=kpr$, put $B=\beta pr$.
Using~\eqref{mt:drop} with $z=Z-kB$ gives
\[
 V\le u_0-2c+\frac{Z^2}{2D}
 +k\big(pr+Z(1-B/D)\big)-k^2\big(B-B^2/(2D)\big).
\]
This concave quadratic has positive derivative and negative value at
$k=\lambda$, completing the short case.

\subsection{Long frame vectors}

For $d\ge c$ we first exclude short dual vectors and then use the
resulting lower bound $m$ on the squared dual minimum to bound all
squared scales by $T_0$. The rank is at least $n_0$ by~\eqref{mt:q}
and the bounds following~\eqref{mt:x}. The last two columns control
the decrease of $f_n$ over an interval of length $a$.
\[
\begin{array}{c|ccrrr}
 [d_-,d_+] & m & T_0& n_0 & a & \omega\\ \hline
 {}[0.44,0.54]&1.30&1.48&58&3.5&0.018\\
 {}[0.54,0.64]&1.72&1.28&58&9.2&0.018\\
 {}[0.64,0.75]&2.17&1.19&125&18&0.0211\\
 {}[0.75,0.796]&2.22&1.22&400&20&0.025
\end{array}
\]
Since $\tau\ge n_0d_-$ and $\Phi_{58}'(\omega)<n_0d_--a$, we have
$k\ge f'_n(\tau-a)\ge \omega$. For any real $\delta$,
\begin{equation}\label{mt:cap}
 f_n(\tau)-f_{n-1}(\tau-\delta)\ge P_0(\delta),\quad
 P_0(t)=\min\{\lambda t,\omega t,\omega a\}.
\end{equation}
Indeed, replace $f_{n-1}$ by $f_n$ and integrate
$\omega\le f'_n(\tau-z)\le\lambda$ for $z\le a$. The function $P_0$
is concave, nondecreasing and $\lambda$-Lipschitz.

\paragraph{Excluding shorter vectors.}
Suppose the squared dual minimum is at most $m$. Since
$m<1/(1-d_-)$, a shortest dual vector is shorter than the frame vector.
Use $s,r,u,z,q$ for this shortest vector and take its whole section.
For this paragraph set $k_+=0.0253$ if $k\le0.0253$.
If $k>0.0253$ take $k_+=\lambda$ and replace $\omega$ in~\eqref{mt:cap}
by $0.025$, valid since
$\tau-a>\Phi'(0.0253)-20>\Phi_{58}'(0.025)$.
Put
\[
 H=1+k_+(1-c-4.60)>0,\qquad \lambda_+=0.0305.
\]
On eigenspaces of $T$ at or below $b$,~\eqref{px:stat} gives
$C\succeq HI-\lambda_+ bQ$. The same holds above $b$ since $Q=pI$,
$C\succeq0$ and $H\le p\lambda_+ b_*$. Hence $z\ge H-\lambda_+ bq$.
Together with $z\ge r$, \eqref{mt:master} and \eqref{mt:cap} this gives
\[
 V\le U-1+r-(H-r-\lambda_+ bq)_+-P_0(1-(1+\eta)U+bq).
\]
Up to $q=(H-r)_+/(\lambda_+ b)$ the right side is nondecreasing
since $P_0$ is $\lambda$-Lipschitz and $\lambda_+>\lambda$.
Thereafter it is nonincreasing by monotonicity of $P_0$. Thus
\begin{equation}\label{mt:inactive}
 V\le U-1+r-P_0\big(1-(1+\eta)U+(H-r)_+/\lambda_+\big).
\end{equation}

On the successive intervals with endpoints
$1,1.25,1.61,2.01,2.22$, truncated at $m$, take $h=1,2,4,7$,
respectively. Then $U\le h(s^{1/h}-1)$. Indeed let the last block
have rank $i$ and scale $t$. If $i\ge h$ then $t\le s^{1/h}$ by
the product bound. If $i=1$, its dual generator lifts to a dual
vector of squared norm at most $1/t+s/4$ by rounding the component
along the chosen vector. Thus for $h=2$ and $i=1$ we get
$t\le4/(3s)\le\sqrt s$.
For $h\ge4$ and $i<h$, the complementary
dual section of rank $i+1$ has squared covolume $s/t^i$. Blichfeldt's
bound gives $s^i t^i\le G_{i+1}^{i+1}\le s^{(1+1/h)i}$, the last
comparison checked at the left endpoint. Thus $t\le s^{1/h}$
in all cases, giving the assertion by monotonicity of $(t-1)/\log t$.

Replace $U$ in~\eqref{mt:inactive} by its upper bound. The resulting
expression is convex in $\log s$ on each interval after splitting at
$s=1/H$. Indeed the argument of $P_0$ is concave in $\log s$ on each
piece. Substitution gives strict negativity at the endpoints and at
that split when present. This proves the claimed lower bound on the
dual minimum.

\paragraph{Bounding the active section.}
Return to the shortest frame vector, so $s\le S_*:=1/(1-d_+)$.
All scales are at most $T_0$. Indeed $S_*<T_0^9$ handles final rank
$i\ge9$. For $i=1$ use $1/T_0+S_*/4<m$ and the lift. For
$2\le i\le8$ with $S_*\ge T_0^i$, Blichfeldt's bound gives
$t^i\le G_{i+1}^{i+1}S_*/m^{i+1}<T_0^i$. The remaining ranks follow
from the product alone. For $1\le t\le T_0$ in the last two rows we have
\[
 t-1-(1+\omega)\log t\le \omega d_- .
\]
This follows by convexity in $\log t$ and checking $T_0$ using
$\log T_0\ge2v+2v^3/3$, $v=(T_0-1)/(T_0+1)$.

In the last two rows use the prefix ending in the last positive
block, empty if there is none. Put $Q_0(v)=58(v^{1/58}-1)$. For the suffix of rank
$j$ and product $y$ we have
\[
 U_0\le Q_0(s/y)\le Q_0(s)-\log y,\qquad
 U_1\le (1+\omega)\log y+j\omega d .
\]
The last estimate follows from the scale bound just proved. For the
prefix, every scale is at most $(s/y)^{1/58}$ since the last occurs at
least $58$ times. Apply monotonicity of $(t-1)/\log t$, then integrate
$Q_0'(v)\ge1/v$ for $v\ge1$.

In the first two rows take the whole section, with $j=0$,
$y=1$ and $U_0=U\le(T_0+1)Q_0(s)/2$ by $\log t\ge 2(t-1)/(t+1)$.
Thus in all rows $U_0\le A_0 Q_0(s)-\log y$, taking $A_0=(T_0+1)/2$
on the first two rows and $A_0=1$ on the other two.

If $\delta\ge a$, then
$U\le(T_0+1)\log s/2\le(T_0+1)Q_0(s)/2$ by
$\log t\ge2(t-1)/(t+1)$. Thus~\eqref{mt:z}, \eqref{mt:master}
and~\eqref{mt:cap} imply
\[
 V\le(T_0+1)Q_0(s)/2-2d+\omega(c-d-a)+p\lambda r.
\]
If $\delta\le a$, write $P_0(\delta)=w\delta$ with
$w\in\{\omega,\lambda\}$. The suffix term $j\omega d$ cancels against
$-jwd$, and the coefficient of $\log y$ is nonpositive. With
$B_0=1+\lambda(1+\eta)$ we get
\begin{align*}
 V&\le B_0 A_0 Q_0(s)-2(1+\omega)d+\omega c+
        \min(p\lambda r,\sigma q)-\omega(b-r)q\\
  &\le B_0 A_0 Q_0(s)-2(1+\omega)d+\omega c+
        p\lambda r(1-\omega(b_*-r)/\sigma)_+ .
\end{align*}
Here we used $k(Y-d)\le \omega(c-d)$ in both cases. The second line
bounds the error term by maximizing over $q\ge0$.
Denote the second line by $B_1(d)$. Both bounds for $V$ are convex in
$d$, as $Q_0(1/(1-d))$ is convex and the last term is the maximum of
zero and a convex quadratic in $1-d$. The bound for $\delta\ge a$ is
negative at all endpoints. For the first three rows, $B_1(d)<0$ at both
endpoints as well. On the final row $B_1(d)<\omega K$ by checking the
endpoints. Thus only the last row with $\delta\le a$ remains.

\subsection{The largest frame parameters}

Assume $0.75\le d\le X$ and $\delta\le a$. Thus
$\omega=0.025$ and $a=20$. By~\eqref{mt:reserve},
$n>400$. If there are at least two positive blocks then
\[
 \sum_{E_i>0}t_i E_i\le f_n(D_0-K)\le f_n(\tau-\delta-K).
\]
Indeed when $u,v\ge K$, convexity and $f_n(K)=0$ give
$f_n(u)+f_n(v)\le f_n(u+v-K)$. Apply this to two of the
arguments $t_i\tau_i$, then use superadditivity.
On $[\tau-\delta-K,\tau-\delta]$ the derivative of $f_n$ is at
least $\omega$, since the left endpoint exceeds $255>\Phi_{58}'(\omega)$.
Integrating on this interval adds $\omega K$ to the lower bound
$P_0(\delta)$ for $f_n(\tau)-f_n(\tau-\delta)$. Hence
$V\le B_1(d)-\omega K<0$, a contradiction.

\paragraph{One large block.}
There is at least one positive block. Indeed successive rounding
and the layer inequality give
\[
 \omega nd-\Phi_{400}(\omega)<E
 \le U-d-(z-r)+\sum_{E_i>0} t_i E_i
 <0.4+\sum_{E_i>0} t_i E_i .
\]
For the last inequality bound $U-d-(z-r)$ by
$(T_0+1)Q_0(s)/2-2d+\omega(c-d)+p\lambda r$, checking the two endpoints
as above. Let $h,t$ be the rank and scale parameter of the unique
positive block. By the initial moment bounds $h\ge58$. Thus $t^h\le s<5$
gives $t<1.03$. Theorem~\ref{tilt:main} bounds the excess by
$\rho h-0.16\sqrt h<\rho h-1.2$. Since $\Phi_{400}(0.025)<1$,
we obtain
\[
 0.01875n-1<E<0.4+1.03\rho h-1.2,\qquad
 1.03\rho h>0.01875n-0.2>\tfrac23\cdot1.03\rho n .
\]
The last comparison uses $n>400$. Thus $h>2n/3$.

The large rank gives two improvements. First, all prefix scales are at
most $(s/y)^{1/h}$, so
\[
 U_0\le h((s/y)^{1/h}-1)\le\log s-\log y+2/n .
\]
Indeed $\log s<1.6$ and $h(e^{v/h}-1)-v\le v^2e^{v/h}/(2h)$
for $v=\log(s/y)$. In particular $h(t-1)\le U_0<1.61$.

Second, use $tT_h$ on the positive block in~\eqref{px:project}.
Write $Q_h$ for the compression of the ambient $Q$ to this block.
Its contribution on the left is
\[
 t\big(\tr T_h+\tr Q_h(T_h-b_h I)\big)+(tb_h-b)\tr Q_h
 \le t S_h+b(t-1)\tr Q ,
\]
since $0\preceq Q_h\preceq pI$ and $b_h\le b$.
By~\eqref{mt:q},
\[
 b(t-1)\tr Q\le
 \frac{4.60\cdot1.61}{(2/3)(b_*-0.25)}(x-d)\le3(X-d).
\]
Thus we can replace $\eta U_0$ in the projection cost by $3(X-d)$,
using $\delta'=(j+1)d-U_0-3(X-d)+(b-r)q$ in~\eqref{mt:master}.

\paragraph{Final comparison.}
If $\delta'\ge a$, the previous estimate for a drop of at least $a$
applies unchanged. Otherwise use the same $v=\lambda-0.1/\sqrt n\ge\omega$ as in~\eqref{mt:reserve}.
Since $K+D\lambda<47$, the formula for $\Phi'$ gives
$\Phi'(v)\le0.006768n/0.1^2<n$. By the estimate in the proof
of~\eqref{mt:slope}, $\Phi(v)\le\Phi_n(v)\le0.083\sqrt n$, so
\[
 \frac{\Phi_n'(v)}n
 \le \frac{0.006768/0.1^2}{(1-\nu\cdot0.083/20)^2}
 <0.75-a/400\le(\tau-a)/n .
\]
Thus $k\ge f'_n(\tau-a)\ge v$. In~\eqref{mt:cap} the drop is at least
$w\delta'$, taking $w=\lambda$ for $\delta'<0$ and $w=v$ otherwise.

As before the terms in $j$ and $\log y$ have nonpositive coefficients.
Keeping $kY$ and $b$ gives
\begin{align*}
 V&\le(1+w)(\log s+2/n)-(2+k+w)d+3w(X-d)+kY\\
  &\hspace{35mm}{}+p\lambda r\big(1-w(b-r)/\sigma\big)_+\\
 &\le(1+\lambda)(-\log(1-d)-2d)
       +\frac{p\lambda(1-d)^2}{4.60}+1.3(X-d).
\end{align*}
Here $\sigma=4.60\lambda$ and $w\ge\lambda-0.1/\sqrt n$, so
\[
 1-w(b-r)/\sigma\le r/4.60+(0.525+0.1/\lambda)/\sqrt n .
\]
Replacing $w,k$ by $\lambda$ costs at most $2\cdot0.1X/\sqrt n$
in the term $-(2+k+w)d$. By~\eqref{mt:slope} the total error beyond
$3\lambda(X-d)$ is therefore at most
\[
 \frac{2(1+\lambda)}n+
 \frac{2\cdot0.1X+0.083+p\lambda(1-0.75)(0.525+0.1/\lambda)}{\sqrt n}
 <\frac{2.06}n+\frac{0.45}{\sqrt n}<1.2(X-d)
\]
by~\eqref{mt:reserve}. Here $3\lambda+1.2<1.3$. The final bound for $V$ is convex in $d$ and
negative at $0.75$ and $X$. To check this use $\log s<1.387$ and
$\log s<1.590$, respectively, by summing the exponential series through
degree $12$ at these upper bounds. This contradicts $V>0$ and proves
\eqref{mt:target}.

Finally, if $E>0$, the maximizing $k$ in~\eqref{mt:target} is positive.
Since $S_n\ge R$ and $\Phi_n(k)\ge Kk$, we have
\[
 n-R\ge n-S_n\ge K+E/k>K+E/\lambda .
\]
This proves Proposition~\ref{prop:mom}.\hfill$\square$

\paragraph{A stronger bound.}
Keeping the last term of $\Phi$ gives a refinement of the proposition.
With the same maximizing slope $k>0$, put $y=\lambda/k-1>0$. Since $S_n\ge R$ and $\Phi_n\ge\Phi$,
\[
 n-R\ge K+E/\lambda+(E/\lambda)y+
          7.52(1-1.5y)_+^2/y .
\]
The right side increases for $y\ge2/3$. For $0<y\le2/3$ the last
two terms sum to $(E/\lambda+16.92)y+7.52/y-22.56$, which is at least
$2\sqrt{752E/3+127.2384}-22.56$ by the arithmetic-geometric mean
inequality. Consequently
\[
 n-R\ge E/\lambda+2\sqrt{752E/3+127.2384}-3.06.
\]

For $E\ge0.01944$ retain the additional term $Dk/2=60\lambda/(1+y)$
from $\Phi(k)/k$. It is at least $1.08$ on $0<y\le2/3$. On
$y\ge2/3$ the sum $(E/\lambda)y+60\lambda/(1+y)$ is nondecreasing
since $E/\lambda\ge60\lambda/(1+2/3)^2$. Thus the gain of $1.08$
holds throughout, so $-3.06$ may be replaced by $-1.98$.

\appendix
\section{Reproducing the arithmetic}\label{app:cert}
The file \texttt{anc/weights.py} gives the three sets of weighted tests
for the fixed Fourier estimates. All other numerical inputs appear in
the paper. Run the six checks from the directory containing the paper
with Python 3.10 or later and assertions enabled.
\begin{center}
\texttt{python3 anc/verify.py}
\end{center}
Only the Python standard library is needed. The following table
lists the programs in the order of the proof, omitting the extension
\texttt{.py}.
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llp{0.59\linewidth}@{}}
\hline
Section & Program & Checks\\
\hline
\ref{sec:fourier} & \texttt{fourier}
 & The three tests~\eqref{fo:test} and the rounding in~\eqref{eq:combined}.\\[2pt]
\ref{sec:small} & \texttt{kernel}
 & Fourier coefficients, integral bounds and constants in~\eqref{eq:alllocal}.\\[2pt]
\ref{sec:contacts} & \texttt{slopes}
 & Frame inequalities and the $500$ updates of the slope.\\[2pt]
\ref{tr:sec} & \texttt{transport}
 & Scalar inequality and transport constant.\\[2pt]
\ref{tilt:sec} & \texttt{tilt} & Sharp bound through rank 57 and additive gain above it.\\[2pt]
\ref{mt:sec} & \texttt{induction} & Parameter choices and all section scales.\\
\hline
\end{tabular}
\end{center}
The programs use integer and rational arithmetic, with directed
bounds for roots, exponentials and logarithms. Floating point is used
only for diagnostic output. The file \texttt{anc/verification.txt}
contains an example transcript.

The grid in Section~\ref{sec:contacts} is independent of dimension.
The initial arc is handled analytically. The scripts certify the finite
calculations. The mathematical arguments still require independent review.

\end{document}